\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,enumitem,microtype,mathrsfs,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sobolev spectra and causal accessibility}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Sobolev extension spectra and causal accessibility of weak null singularities},
  pdfsubject={Sharp Sobolev extension spectra and causal accessibility of weak null singularities},
  pdfkeywords={Rosen plane waves, weak null singularities, Sobolev extensions, Orlicz spaces, causal accessibility}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\dd}{\mathrm d}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\R}{\mathbb R}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\W}{C^0\cap W^{1,p}_{\loc}}
\allowdisplaybreaks[2]
\begin{document}

\title{Sharp Sobolev extension spectra and causal accessibility\\ of weak null singularities}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-7mm}

\begin{abstract}
For Rosen plane waves with a positive definite limiting transverse metric, we characterize the exponents $1\le p\le\infty$ for which a continuous $W^{1,p}_{\loc}$ metric extension admits a smooth future timelike crossing. On the full longitudinal product the criterion is $L^p$ integrability of the transverse metric derivative in the affine null coordinate, with no symmetry assumption on the extension. Four-dimensional vacuum examples realize every downward closed spectrum, including the empty set.

A causal curve may reach a boundary point at which no smooth timelike crossing exists. For one logarithmic vacuum wave the exponents admitting a causal endpoint at an interior label of the null face form $\{1\}$ on a past-complete product and $[1,\infty)$ on a bounded restriction. On the latter domain, for Young functions $\Phi$ dominating a power $t^{p_0}$ with $p_0>4$, such an endpoint exists in an extension with metric gradient in $L^\Phi_{\loc}$ precisely when $\int^\infty t^{-2}\log\Phi(t)\,\dd t$ converges. We prove the obstruction by an Osgood deformation and a geometric argument locating nearby observers on the same face. For each countable family of convergent tests we construct one corner extension satisfying them all.
\end{abstract}


\section{Introduction and main results}
A transverse metric with a positive definite limit can be continued across a null face by freezing its coefficients. The resulting continuous metric may have poorly integrable first derivatives. Can a different embedding into a smooth extension manifold improve their integrability? For a Rosen wave the answer depends on two choices. One must specify how the boundary is reached and how much of the original spacetime the embedding must contain.

A single example illustrates both choices. On a bounded null rectangle, a vacuum wave admits an extension in every finite Sobolev power in which the incoming null generators converge. At fixed angle, their longitudinal labels collapse to one point. No smooth timelike crossing reaches that point. Restoring the past of the same wave rules out even a single such causal endpoint for every $p>1$. Throughout this comparison we keep the reference endpoint away from the upper longitudinal cut.

\paragraph{Extension conventions.}
An extension is a smooth isometric embedding into a smooth manifold of the same dimension with continuous nondegenerate Lorentzian metric and proper open image $\mathcal O$. We impose no field equation on the added region. We call the extension \emph{future} if a smooth future timelike curve in the image reaches a point outside it with timelike tangent there. We write $\iota$ for the embedding and $\widetilde g$ for the extension metric. A \emph{causal endpoint} only requires convergence of the image of a future causal curve to a point outside $\mathcal O$. In the endpoint tests we take the incoming curve to be regular $C^1$ in the original spacetime, with no terminal tangent required. The limiting curves on a boundary graph in Section~\ref{sec:advance171} are instead locally Lipschitz, with nonzero future causal derivative almost everywhere. All regularity refers to smooth charts of the extension. Write
\[
 \mathcal S(M,g)=\{p\in[1,\infty]:\text{a future }\W
 \text{ metric extension exists}\}.
\]
Here $[1,\infty]$ includes the exponent $\infty$. The inclusion $L^q(K)\subset L^p(K)$ for $q\ge p$ on compact coordinate sets makes $\mathcal S(M,g)$ downward closed. A face-specific test will additionally prescribe the limiting null coordinates of the incoming curve.

\needspace{9\baselineskip}
\subsection{The full longitudinal product}
Let $d\ge1$ and consider
\begin{equation}\label{eq:rosen}
 g=-2\dd u\dd V+\gamma_{ij}(V)\dd x^i\dd x^j,
 \quad (u,V,x)\in\R\times(-\epsilon,0)\times\R^d,
\end{equation}

where $\gamma$ is smooth and positive definite for $V<0$ in the indicated interval and $\gamma(V)\to\gamma_0>0$ as $V\uparrow0$. We use the time orientation of $\partial_u+\partial_V$.
\begin{theorem}[Full product]\label{thm:rosen}
For the metric \eqref{eq:rosen},
\[
 \mathcal S(M,g)=\{p\in[1,\infty]:\gamma'\in L^p(-\delta,0)
 \text{ for some }0<\delta<\epsilon\}.
\]
This holds without a symmetry assumption on the embedding or the extension.
\end{theorem}
\begin{theorem}[Vacuum realization]\label{cor:spectrum}
Every downward closed subset of $[1,\infty]$ occurs as $\mathcal S(M,g)$ for a continuously future-extendible four-dimensional Ricci-flat metric of the form \eqref{eq:rosen}.
\end{theorem}

\subsection{A single causal endpoint}
A finite upper cut in $u$ introduces a smooth future side. We therefore ask specifically for a limit on the $V=0$ face.
\begin{theorem}[A causal endpoint on the null face]\label{thm:rosen197}
Consider
\begin{equation}\label{eq:rosen197}
 M=(-\infty,u_+)\times(-\infty,0)\times\mathbb T^2,\qquad
 g=-2\dd u\dd V+\gamma_{ij}(V)\dd y^i\dd y^j,
 \qquad u_+<\infty,
\end{equation}
where $\gamma$ is smooth and positive definite for $V<0$, uniformly bounded and uniformly positive on $(-\infty,0)$, and has a positive continuous limit at $0$. For $1\le p\le\infty$ the following are equivalent:
\begin{enumerate}
\item There is a continuous nondegenerate $W^{1,p}_{\loc}$ metric extension with a future causal curve ending outside the original image at a reference label $V\to0$, $u\to u_*<u_+$ finite.
\item $\gamma'\in L^p(-\epsilon,0)$ for some $\epsilon>0$.
\end{enumerate}

This is a statement about the face $V=0$ at an interior limiting $u$. The product extends smoothly in $u$ away from that face. The simultaneous limit $u\to u_+$, $V\to0$ is outside the assertion.
\end{theorem}
Theorem~\ref{thm:corner168} gives a vacuum example showing why the past domain matters. For the full past in \eqref{eq:rosen197} its face admits exactly $p=1$. After restriction to a bounded rectangle, the same wave has causal endpoints in an extension belonging to every finite $W^{1,p}_{\loc}$. The construction identifies distinct longitudinal labels at each angle.

\subsection{A sharp test on one bounded vacuum collar}
For a finite Young function $\Phi$ as in Section~\ref{sec:advance169}, set
\begin{equation}\label{test}
 J_\Phi=\int_{t_0}^\infty \frac{\log\Phi(t)}{t^2}\,\dd t,\qquad \Phi(t_0)>1.
\end{equation}
Write $\partial\widetilde g\in L^\Phi_{\loc}$ if on each compact coordinate set the weak derivatives satisfy $\int\Phi(c|\partial\widetilde g|)<\infty$ for some $c>0$. The following result distinguishes the regularity of one extension of the entire collar from the regularity inferred by examining just one curve.

\needspace{15\baselineskip}
\begin{theorem}[Fixed vacuum collar]\label{main}
Fix $s>1$ and the bounded vacuum product \eqref{eq:rosen168} constructed in Section~\ref{sec:advance168}. Suppose $\Phi(t)\ge c_0t^{p_0}$ for all sufficiently large $t$, with $c_0>0$ and $p_0>4$. The following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item Some continuous nondegenerate extension with $\partial\widetilde g\in L^\Phi_{\loc}$ admits a causal endpoint with $V\to0$ and $u\to u_*\in(-1,1)$.
\item $J_\Phi<\infty$.
\end{enumerate}
If (ii) holds, one can realize all constant-$u$, fixed-angle null endpoints simultaneously, even for a prescribed countable family of convergent tests. If (ii) fails, every causal endpoint of a smooth globally hyperbolic four-dimensional spacetime in a continuous extension satisfying $\partial\widetilde g\in L^\Phi_{\loc}$ is timelike-accessible.
\end{theorem}

The last assertion alone does not put the crossing on the intended reference face. The proof of Theorem~\ref{main} in Section~\ref{applications} uses the location of the original curve below the graph, monotonicity of both null coordinates, and an open family of observers. The distinction is essential on a finite product, whose regular upper $u$ side always allows smooth extensions.

\subsection{Relation to earlier work}
David \cite{David} studied vacuum plane waves with divergent tidal forces and finite distortion. Holland and Sparling \cite{HS} analyzed coordinate singularities of Rosen descriptions. Here the limiting screen is positive definite. Our question concerns the weak derivatives of an extended metric in an arbitrary smooth structure at the boundary. For a curvature-based obstruction at Lipschitz regularity in a double-null setting, see Sbierski \cite{SbierskiCurv}.

The area-radius current in \cite{LiS} and the generatorwise shear estimates in \cite{LiV} address related extension problems. In the present setting a parallel null direction and transverse translations yield a signed test for each entry of the screen derivative. This is what gives necessity at all exponents even when the shear oscillates. The vacuum realizations are plane waves and torus quotients. They do not concern generic asymptotically flat initial data.

Sbierski \cite[Proposition~3.5 and Example~3.10]{SbierskiUnique} distinguishes the behavior of causal endpoints in Lipschitz and continuous extensions. Cameron and Sbierski \cite[Examples~4.1 and 4.5, Corollary~4.6]{CS} construct continuous corner extensions on finite domains and exhibit the role of global geometry in a symmetry-restricted setting. Here we estimate the full gradient on both sides of the embedded image and obtain matching existence and exclusion statements on the same vacuum collar. The exclusion allows arbitrary smooth isometric embeddings. We use the time reverse of the completeness theorem of Galloway, Ling and Sbierski \cite{GLS154} on the product with complete past. Numbered references to these works use the linked preprints.

\paragraph{Structure of the proof.}
Sections~\ref{sec:extension} and \ref{vac} prove Theorems~\ref{thm:rosen} and \ref{cor:spectrum}. Sections~\ref{sec:advance168}--\ref{sec:advance169} construct the vacuum corner and establish the Orlicz criterion for timelike accessibility. Two routes from a crossing to a family of observers follow. Sections~\ref{sec:advance170} and \ref{sec:advance171} use connection energy and propagation along null curves. Section~\ref{sec:advance172} uses first tangential bounds on the reference metric and only continuity on the extension side. For Theorems~\ref{thm:rosen197} and \ref{main}, the latter route needs only the order assumptions in Section~\ref{sec:advance170} and the elementary comparison in Lemma~\ref{lem:vertical171} from Section~\ref{sec:advance171}. Section~\ref{applications} completes the proofs.

\section{A current for each transverse component}\label{sec:extension}
The two Rosen products and their rectangular restrictions are globally hyperbolic. Indeed $u+V$ is temporal and the future causal inequality gives, on any fixed optical rectangle with lower screen bound $mI$,
\begin{equation}\label{travel}
 \operatorname{length}_{\rm Eucl}(x)\le
 (2\Delta u\,\Delta V/m)^{1/2}.
\end{equation}
This follows by Cauchy--Schwarz and applies also to a lifted torus path. Between fixed endpoints the null coordinates stay in a compact interior rectangle. The estimate bounds the transverse range, and parametrization by $u+V$ gives uniformly Lipschitz curves there. Limit-curve compactness gives closed, hence compact, causal diamonds.

\paragraph{Time orientation and graph charts.} We may work with a time-oriented extension in arguments at a prescribed endpoint. Indeed, lift the embedding to the time-orientation double cover by choosing the cone containing the images of future timelike vectors. This gives a smooth embedding onto one component over $\mathcal O$ when the original spacetime is connected. A convergent tail lies eventually in an evenly covered box and its continuous lift stays in a single sheet, so it converges to a lift of the endpoint. The lifted image is proper, and the covering projection is a smooth local isometry. Crossings and all local estimates in that sheet therefore descend. When using a graph obtained upstairs we only need its lower region to project into $\mathcal O$ and its graph to project outside $\mathcal O$. The latter follows because a limit of the lifted image projecting to an interior point must, by the local section over that point, belong to the lifted image.

At a timelike-accessible future boundary point of a globally hyperbolic spacetime we use \cite[Proposition~2.3 and Remark~2.6(2)]{SbierskiUnique}. We may choose the chart so that a prescribed smooth timelike crossing is its central vertical near the endpoint. After shrinking, the original image contains
\begin{equation}\label{eq:chart}
 \mathcal U=\{(t,z):z\in B,\ t_0<t<f(z)\}
\end{equation}

where $B$ is a bounded spatial ball, $f$ is Lipschitz, the graph lies outside $\mathcal O$, and $\partial_t$ is uniformly future timelike. The closure lies in a compact subset of the chart. We always shrink so that the bottom over $\overline B$ is in the image, $\inf_{\overline B}(f-t_0)>0$, and the graph is achronal throughout the comparison box. Here achronality excludes piecewise smooth timelike joins in that box. There are uniform inner and outer comparison cones, with $t$ increasing on future causal paths and $|\dd z/\dd t|\le C$. The connected region below the graph has the future orientation of the central crossing. We never require the entire image in the box to lie below the graph.

We use the following elementary consequence repeatedly. A future timelike segment in the box ending strictly below the graph must have stayed below it. Otherwise from an intersection with the graph we could follow the segment and then the vertical up to the graph, contradicting achronality. When using this observation we choose the box so that the vertical continuation is inside it, and all segments under consideration are above the bottom. All tensor component bounds below refer to the indicated chart.
\begin{lemma}\label{lem:accel}
In a $C^0\cap W^{1,p}_{\loc}$ extension, $1\le p\le\infty$, the vertical unit observer $T=\lambda^{-1}\partial_t$, $\lambda=(-g(\partial_t,\partial_t))^{1/2}$, satisfies $\Gamma,\nabla T\in L^p$ on a relatively compact chart of the form \eqref{eq:chart}. Almost every vertical curve has finite total acceleration $\int |\nabla_TT|\dd\tau$ up to its endpoint. Here $\Gamma$ denotes the array of Christoffel symbols in the extension chart, and the acceleration norm is the Lorentzian norm on $T^\perp$.
\end{lemma}
\begin{proof}
The metric and its inverse are uniformly bounded on the chart, and its volume density and $\lambda$ have positive upper and lower bounds. The coordinate formulas for the connection and for $\partial\lambda$ give $|\Gamma|+|\nabla T|\lesssim|\partial g|$. On a relatively compact chart $L^p\subset L^1$; Fubini gives the assertion, since $\dd\tau=\lambda\dd t$. The chart is smooth on the original image, so all observer identities used below are classical there.
\end{proof}

\begin{lemma}[Transfer on a graph]\label{transfer}
For either product or a restriction of the two null intervals retaining the face $V=0$, suppose a chart \eqref{eq:chart} in a $\W$ extension has $V\to0$ on almost every vertical as $t\uparrow f(z)$. Then $\gamma'\in L^p(-\delta,0)$ for some $\delta>0$.
\end{lemma}
\begin{proof}
Write $x$ also for the periodic coordinates in the torus case. Set
\[
 K=\partial_u,\quad X_i=\partial_{x^i},\quad
 b=-g(K,T),\quad k=K/b,\quad Z_i=g(X_i,T)/b,\quad S_i=X_i+Z_iK.
\]
Here $b>0$, $K$ is parallel, $K^\flat=-\dd V$, and $X_i$ are Killing. Shrink to a compact bottom slice in the image. Since $V$ increases along each vertical, $\gamma$ and its inverse are uniformly bounded above that slice. The fields $k,S_i$ have bounded chart components since $g(k,T)=-1$, $k$ is null, $S_i\perp T$ and $g(S_i,S_j)=\gamma_{ij}$. Indeed the positive definite metric $g+2T^\flat\otimes T^\flat$ is uniformly comparable to the Euclidean chart metric.

For fixed $i,j$ (no summation in the next identities), parallelism and $\nabla_{X_j}X_i=\gamma'_{ij}K/2$ give
\begin{align}
 \dd\log b(Y)&=-g(k,\nabla_Y T),\qquad
 T Z_i=b^{-1}g(S_i,\nabla_T T),\label{observer}\\
 S_j Z_i&=-\tfrac12\gamma'_{ij}+b^{-1}g(S_i,\nabla_{S_j}T),\label{current}\\
 \diver S_j&=K Z_j=g(S_j,\nabla_k T),\qquad S_jV=0.\label{div}
\end{align}
For example, differentiating the quotient gives
$bY Z_i=g(\nabla_Y X_i,T)+g(S_i,\nabla_Y T)$.
The first term vanishes for $Y=T$ by the Killing equation and for $Y=K$ by commutation. Lemma~\ref{lem:accel} and \eqref{observer} first bound $|\log b|$ and then $|Z_i|$ along almost every vertical, with constants depending on the line.

Choose a positive-measure set $E\Subset B$ of lines on which these bounds are uniform. By restriction we can take a common time $t_1$ above the bottom and below their graph, and $V(t_1,z)<-\delta$ on $E$. This follows by countable exhaustion using rational times and bounds. Let $\Phi\ge0$ be smooth with compact support in $(0,\infty)$ and equal to one on the selected $b$ range. Choose a nonnegative smooth chart cutoff $\zeta$ supported away from the lateral and bottom edges and equal to one on these lines above $t_1$ up to the graph. Put $F(r)=\arctan r$.

For signed $\psi\in C^\infty_c(-\delta,0)$ integrate the divergence of
$\zeta\Phi(b)\psi(V)F(Z_i)S_j$.
To justify this, first multiply by a Lipschitz cutoff vanishing for $f(z)-t<\tau$ and equal to one for $f(z)-t>2\tau$. Its derivative contributes at most
\[
 C\int_B\int_1^2|\psi(V(f(z)-\tau r,z))|\,\dd r\,\dd z=o(1)
\]
by dominated convergence, since $\psi$ vanishes near zero and $V\to0$ for almost every label. For fixed $\tau$ the current has compact interior support. The Lipschitz cutoff is admissible by approximation there, or by the weak product rule. The remaining terms pass to the limit because $\gamma'$ is bounded on the test support and $\nabla T$ is integrable. By \eqref{div} the derivative of $\psi$ drops out. Equations \eqref{observer}--\eqref{div} give
\begin{equation}\label{dual}
 \left|\int_{\mathcal U}\psi(V)\gamma'_{ij}(V)\zeta\Phi(b)F'(Z_i)\,\dd\mu_g\right|
 \le C\int_{\mathcal U\cap\{b\in\operatorname{supp}\Phi\}}
 |\psi(V)|(1+|\nabla T|)\,\dd\mu_g .
\end{equation}
Put $D_\Phi=\mathcal U\cap\{b\in\operatorname{supp}\Phi\}$. For each $z$ the map $t\mapsto V(t,z)$ is strictly increasing with $\partial_tV=\lambda b$, uniformly bounded below on $D_\Phi$. Thus
\[
 \int_{D_\Phi}|\psi(V)|^r\,\dd\mu_g\le C |B|\int_{-\delta}^0|\psi(v)|^r\,\dd v\qquad(1\le r<\infty).
\]
The corresponding supremum estimate is immediate. Taking $r=p'$ and applying H\"older to \eqref{dual} bounds its right side by $C\|\psi\|_{L^{p'}}$. This uses no connectedness of the intersection of a vertical with $D_\Phi$.

Let $B_v$ be the set of labels meeting level $v$ and let $t(v,z)$ denote the unique meeting time. By the implicit function theorem the inverse is smooth on its open domain. In the signed integral on the left of \eqref{dual}, Fubini and the same substitution produce the pairing with $W_i(v)\gamma'_{ij}(v)$, where
\[
 W_i(v)=\int_{B_v}
 \left.\frac{\zeta\Phi(b) F'(Z_i)\sqrt{|\det(g_{\mu\nu})|}}{\lambda b}
 \right|_{(t(v,z),z)}\,\dd z .
\]
The cutoff gives an upper bound. Every line of $E$, after discarding the exceptional null set, meets each $v\in(-\delta,0)$ above $t_1$. Both cutoffs equal one there and $F'(Z_i)=(1+Z_i^2)^{-1}$ has a uniform positive lower bound. Hence $W_i(v)\ge c|E|$ independently of $v$.

Duality now gives $W_i\gamma'_{ij}\in L^p$. At $p=1$ use the total variation bound on compact subintervals and exhaust the interval. At $p=\infty$ use $L^1$ duality. The lower bound removes the weight.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rosen}]
The estimates through \eqref{observer} in the proof of Lemma~\ref{transfer} use only the compact bottom slice, the screen bounds and finite acceleration. In particular they precede any use of the terminal condition on $V$. On almost every vertical they give bounded coordinate speeds on that line, since
\[
 \partial_t V=\lambda b,\qquad \partial_t x=\lambda b\gamma^{-1}Z,\qquad
 2\partial_t u\,\partial_t V=\lambda^2+\gamma(\partial_t x,\partial_t x).
\]
Thus all coordinates have finite limits. A negative $V$ limit would put the endpoint in the image. Lemma~\ref{transfer} proves necessity. Conversely $\gamma'\in L^p$ gives an absolutely continuous representative up to zero with the prescribed trace. Constant continuation gives the desired extension, crossed by fixed-angle lines $u=u_*+V$.
\end{proof}

\section{Realizing the spectra in vacuum}\label{vac}
In dimension four use the polarized vacuum ansatz
\[
 g=-2\dd u\dd V+R(V)^2(e^{2Q(V)}\dd x^2+e^{-2Q(V)}\dd y^2).
\]

For $a_\pm=Re^{\pm Q}$, $x^+=x$, $x^-=y$, the only nonzero Christoffel symbols up to symmetry are $\Gamma^u_{ii}=a_i a_i'$ and $\Gamma^i_{Vi}=a_i'/a_i$ for $i\in\{+,-\}$ without summation. With the convention $\mathcal R(X,Y)Z=\nabla_X\nabla_YZ-\nabla_Y\nabla_XZ-\nabla_{[X,Y]}Z$ this gives
$g(\mathcal R(\partial_i,\partial_V)\partial_V,\partial_i)=-a_i a_i''$. Contracting gives
\[
 \operatorname{Ric}_{VV}=-a_+''/a_+-a_-''/a_-=-2(R''/R+(Q')^2),
\]
and all other Ricci entries vanish. Suppose $Q$ has a finite limit and
$\int_0^\epsilon t|Q'(-t)|^2\,\dd t<\infty$. After decreasing $\epsilon$, solve
\begin{equation}\label{volterra}
 R(V)=1-\int_{-\epsilon}^V(V-w)R(w)Q'(w)^2\,\dd w.
\end{equation}
The integral operator on $C[-\epsilon,0]$ has norm bounded by the weighted integral, which we take below $1/3$. Continuity at zero follows by dominated convergence. The convergent Neumann series gives $|R-1|\le1/2$, and positivity then yields $R\le1$. Differentiation gives the vacuum equation. Since $R=(\det\gamma)^{1/4}$ and $Q=\tfrac14\log(\gamma_{11}/\gamma_{22})$, the criterion is precisely $R',Q'\in L^p$ near zero.

\begin{proof}[Proof of Theorem~\ref{cor:spectrum}]
Write $t=-V$ and $\ell=\log(e/t)$. In each example below $t|Q'(-t)|$ is bounded. To see why the radius imposes no further condition at a finite exponent, set $f(t)=|Q'(-t)|$. From the initial value of $R'$ and the vacuum equation,
\[
 |R'(-t)|\le\int_t^\epsilon f(y)^2\dd y
 \le \|yf(y)\|_\infty\int_t^\epsilon f(y)\,\frac{\dd y}{y}.
\]
Extend $f$ by zero beyond $\epsilon$. For $1\le p<\infty$, Minkowski's inequality gives
\[
 \left\|\int_1^\infty f(tz)\frac{\dd z}{z}\right\|_{L^p(0,\epsilon)}
 \le \|f\|_p\int_1^\infty z^{-1-1/p}\dd z=p\|f\|_p .
\]
For bounded $f$ the first integral estimate gives bounded $R'$ directly. The same bounds give $\int_0^\epsilon t f(t)^2\dd t<\infty$ whenever $f\in L^1$.

For $Q=t^\alpha\ell^{-q}$, $0<\alpha<1$, one has $f(t)\asymp t^{\alpha-1}\ell^{-q}$. Thus $p_*=1/(1-\alpha)$ is the endpoint, included exactly when $p_*q>1$. For $Q=\ell^{-b}$, $b>0$, one has $f(t)=b/(t\ell^{b+1})$, giving $\{1\}$. For $Q=t\ell^q$, $q>0$, one has $f(t)=|\ell^q-q\ell^{q-1}|$, which is unbounded but belongs to every finite $L^p$, and constant $Q$ gives the whole spectrum.

For the empty spectrum take $Q=\int_{\ell}^\infty y^{-a}\sin y\dd y$ with $1/2<a\le1$. The integral converges by Dirichlet's test. The weighted square integral is bounded by $\int_{\log(e/\epsilon)}^\infty y^{-2a}\dd y$, whereas the first-power integral is $\int_{\log(e/\epsilon)}^\infty y^{-a}|\sin y|\dd y=\infty$, by summing over the middle thirds of successive half-periods. This exhausts the downward closed subsets.
\end{proof}

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Polarization $Q(-t)$ & Parameters & Future spectrum\\
\midrule
$\displaystyle\int_\ell^\infty y^{-a}\sin y\,\dd y$ & $1/2<a\le1$ & $\varnothing$\\[3pt]
$\ell^{-b}$ & $b>0$ & $\{1\}$\\
$t^{1-1/p_*}\ell^{-q}$ & $1<p_*<\infty$, $q\le1/p_*$ & $[1,p_*)$\\
$t^{1-1/p_*}\ell^{-q}$ & $1<p_*<\infty$, $q>1/p_*$ & $[1,p_*]$\\
$t\ell^q$ & $q>0$ & $[1,\infty)$\\
Constant & & $[1,\infty]$\\
\bottomrule
\end{tabular}
\end{center}
\noindent In the table $\ell=\log(e/t)$ and $R$ is determined by \eqref{volterra}. In particular, an oscillatory polarization can converge with infinite total variation while the focusing integral remains finite.

\begin{example}[Unbounded curvature with square-integrable first derivatives]
Take $Q'(-t)=t^{-1/4}\sin(t^{-1})$. Then $Q'\in L^2$, so $R'$ is bounded by \eqref{volterra}. Along $t=(2\pi n)^{-1}$ we have $Q'=0$ and $|Q''|=t^{-9/4}$. The tidal components $-a_\pm''/a_\pm$ in the parallel transverse frame $a_\pm^{-1}\partial_{x^\pm}$, with $(x^+,x^-)=(x,y)$, are unbounded along a fixed-$u$ null geodesic. The metric still admits a continuous $W^{1,2}_{\loc}$ extension.
\end{example}

\section{A vacuum wave and its bounded restriction}\label{sec:advance168}
Fix $s>1$. On the product \eqref{eq:rosen197} take $u_+=2$, write $x=-V$ and $\ell=\log(1/x)$ near zero, and choose a smooth cutoff $0\le\chi\le1$ equal to one for $0<x<x_0$ and zero for $x\ge2x_0$, with $2x_0<e^{-e}$. Define
\[
 q(-x)=\frac{\chi(x)}{x\ell^s}\quad(0<x<2x_0),\qquad
 q(-x)=0\quad(x\ge2x_0),\qquad Q(V)=\int_{-\infty}^V q(w)\,\dd w.
\]
Solve \eqref{volterra} with $\epsilon=2x_0$ and continue $R=1$ to the past. Indeed $\int_{-2x_0}^0 q\,\dd V\le \int_{\log(1/(2x_0))}^\infty r^{-s}\,\dd r<\infty$, and the weighted square integral is bounded by the same tail with exponent $2s$, tending to zero as $x_0\downarrow0$. Thus for small $x_0$ the screen $\gamma=R^2\operatorname{diag}(e^{2Q},e^{-2Q})$ is uniformly positive and bounded. Near zero,
\[
 |R'(-x)|\le\int_x^{2x_0}\frac{\dd t}{t^2\log^{2s}(1/t)}
 =O(x^{-1}\ell^{-2s}),\qquad |\gamma'(-x)|\asymp x^{-1}\ell^{-s}.
\]
The first bound follows by differentiating $x^{-1}\ell^{-2s}$, and the second by the two logarithmic derivatives of the diagonal entries. These estimates imply $\gamma'\in L^1$ near zero and $\gamma'\notin L^p$ there for $p>1$. We return to the causal endpoints of the past-complete spacetime in Section~\ref{applications}. Restrict this Ricci-flat solution to
\begin{equation}\label{eq:rosen168}
 (-1,1)_u\times(-x_0,0)_V\times\mathbb T^2,\qquad
 g=-2\dd u\dd V+\gamma(-x)_{ij}\dd y^i\dd y^j.
\end{equation}
Write $G(x)=\gamma(-x)$ for $x>0$ and $G(0)=\gamma_0$.
\begin{theorem}[A vacuum corner with subexponential integrability]\label{thm:corner168}
For every $s>1$, the Ricci-flat spacetime \eqref{eq:rosen168} has an isometric extension with a continuous nondegenerate metric $\widetilde g$ such that, on compact coordinate sets,
\begin{equation}\label{eq:subexp168}
 \int \exp\big(c|\partial\widetilde g|^\alpha\big)\dd z<\infty
 \quad\text{for every }0<\alpha<1\text{ and every }c>0.
\end{equation}
In particular it belongs to $C^0\cap\bigcap_{1\le p<\infty}W^{1,p}_{\loc}$. Every fixed-angle, constant-$u$ null geodesic at the singular face has a limit point in this extension; the same is true of timelike geodesics approaching that face with bounded $u$. For each angle all such limiting points coincide at a corner. No such corner point belongs to the future boundary defined by a smooth timelike curve through the endpoint. At every corner $\exp(c|\partial\widetilde g|)$ fails to be locally integrable for every $c>0$.
\end{theorem}
\begin{proof}
The change of null coordinates below uses the longitudinal compression of \cite[Example~4.1]{CS} with a variable scale $h$. Two estimates govern its choice. The integral of $1/h$ must be finite for the endpoint to occur at finite coordinate time, while the large derivative of the added metric will be of order $|h'|$ on a strip whose width is proportional to $h$.

Fix $b>1$ and set $A(\ell)=\ell(\log\ell)^b$, $h(x)=xA(\ell)$. Introduce new null-plane coordinates
\begin{equation}\label{eq:map168}
 P=u h(x),\qquad W=-\int_0^x\frac{\dd t}{h(t)}=-\frac{(\log\ell)^{1-b}}{b-1}.
\end{equation}
The integral is finite since $b>1$, and $h(x)>0$ for $x>0$. The map is a smooth diffeomorphism in the interior onto the open cusp $W_0<W<0$, $|P|<h(x(W))$, times the torus. Its Jacobian in absolute value is one, because $P_u=h$ and $W_x=-1/h$. Direct differentiation gives
\begin{equation}\label{eq:cornerbase168}
 g=-2\dd P\dd W-2P h'(x)\dd W^2+G(x(W)).
\end{equation}
Choose a smooth compactly supported scalar function $\eta$ equal to its argument on $[-1,1]$, supported in $[-2,2]$. Take the extension domain $\mathbb R_P\times(W_0,\rho)_W\times\mathbb T^2$ with $W_0=W(x_0)$ and $\rho>0$. For $W_0<W<0$ set
\[
 H(P,W)=-2h(x)h'(x)\eta(P/h(x)),\qquad
 \widetilde\gamma(W)=G(x(W)).
\]
For $W\ge0$ set $H=0$ and $\widetilde\gamma=\gamma_0$. Define $\widetilde g=-2\dd P\dd W+H\dd W^2+\widetilde\gamma(W)$. The $2\times2$ null-plane determinant is exactly $-1$. Since $hh'=O(xA^2)\to0$, the metric is continuous and nondegenerate across the entire line $W=0$. Its restriction to the embedded original domain is precisely \eqref{eq:cornerbase168}. The reference field equations are not imposed on the added region.

We verify the full gradient, including the taper outside the original image. With a prime on $A$ denoting $\ell$-differentiation, $h'=A-A'$ and $h''=-(A'-A'')/x$. Hence $|h'|\asymp A$, $h|h''|\lesssim A^2$. On $|P|\le2h$ one has
\[
 |\partial_P H|\le C A(\ell),\qquad
 |\partial_W H|\le C h\big((h')^2+h|h''|\big)\le C x A(\ell)^3.
\]
Both derivatives vanish outside this support for $W<0$. The second estimate is uniformly bounded. The screen derivative satisfies $|\partial_W\widetilde\gamma|\le Ch(x)/(x\ell^s)=C\ell^{1-s}(\log\ell)^b$, also uniformly bounded. Integration by parts from $W<0$ and $W>0$ gives these as weak derivatives: the continuous traces agree at $W=0$, and the bounds below show local integrability, so no interface measure appears. The large first derivative is confined to a strip of width at most $4h$, whose area element after the change of the $W$ variable is at most $4\dd x$. Therefore, for $0<\alpha<1$ and $c>0$ the potentially divergent part of \eqref{eq:subexp168} is bounded by
\[
 C\int_0^{x_0}\exp(C_c A(\ell)^\alpha)\dd x
 =C\int_{\ell(x_0)}^\infty\exp(-\ell+C_c\ell^\alpha(\log\ell)^{b\alpha})\dd\ell<\infty.
\]
All the remaining terms have bounded gradient on relatively compact sets. On the smaller original cusp $|P|<h$ the exact identity $\partial_P H=-2h'$ holds. Every neighborhood of $(0,0,y_*)$ contains the terminal cusp over an angular ball of positive measure. The integral of $\exp(c|\partial_P H|)$ there, per unit angular coordinate volume, is $2\int_0^{x_1}\exp(2c|h'|)\dd x=\infty$ on every terminal interval since $|h'|/\ell\to\infty$. This proves failure at $\alpha=1$. The assertion for every $c>0$ is invariant under smooth chart changes, by the two-sided local derivative comparison up to multiplicative and additive constants.

Every curve with $x\downarrow0$, bounded $u$ and fixed or convergent angle has $P,W\to0$ by \eqref{eq:map168}. For a causal curve, angle convergence follows from the causal inequality $|\dot y|\le C\sqrt{\dot u\dot V}$ and Cauchy--Schwarz over each tail, since the two increasing null coordinates have finite limits. In particular the null geodesics of constant $u,y$ and the future timelike geodesics $u=u_*-c_0x$, $y$ constant, $c_0>0$, have such limits; these are geodesics because the base metric is flat and the angular velocities vanish. They may be restricted to sufficiently late initial points. The remaining affine parameter for the null lines and proper time for the timelike lines are finite. At any corner $(0,0,y_*)$ the limiting metric is $-2\dd P\dd W+\gamma_0$. A smooth timelike curve ending there must have both $P$ and $W$ tangent components nonzero. But along every curve in the cusp approaching this corner,
\[
 \frac{|P|}{|W|}\le \frac{h(x)}{|W(x)|}\longrightarrow0.
\]
For a smooth timelike terminal tangent this is impossible, since its ratio would converge to the nonzero absolute ratio of those components. Thus the corner is not a timelike-accessible future boundary point.
\end{proof}

The bounded restriction has an ordinary smooth future side at $u=1$ for $V<0$. The content of the construction is the behavior at $V=0$. The proof in Section~\ref{applications} will explain why the corner cannot occur at an interior label when the original product is complete to the past.

\begin{remark}[The singularity of the reference wave]\label{tidal}
In the notation of Section~\ref{vac}, $a_\pm''/a_\pm=\pm(q'+2R'q/R)$ by the vacuum equation. On the terminal interval $q'=x^{-2}\ell^{-s}(1-s/\ell)$, whereas $R'q/R=O(x^{-2}\ell^{-3s})$. Thus both transverse tidal components along fixed-angle constant-$u$ null geodesics, with affine parameter $V$ and the parallel screen frame of Section~\ref{vac}, have magnitude comparable to $x^{-2}\ell^{-s}$. The corner construction changes neither these measurements nor the original metric.
\end{remark}

\section{Timelike accessibility under an Osgood modulus}\label{osgood}
Given a causal endpoint, one has to deform the incoming curve while keeping its entire tail in the original image. We first record the exponential case to identify the threshold suggested by the explicit corner.
\begin{lemma}[Exponential derivative integrability implies an Osgood modulus]\label{lem:modulus168}
Let $g$ be continuous with weak first derivatives on a coordinate neighborhood in dimension $n\ge2$. If $\exp(c|\partial g|)\in L^1_{\loc}$ for some $c>0$ on each compact subneighborhood (with $c$ allowed to depend on it), then locally
\begin{equation}\label{eq:loglip168}
 |g(z)-g(z')|\le C|z-z'|\log(e/|z-z'|)
\end{equation}
for sufficiently small $|z-z'|$. In particular the metric has a modulus $\omega$ satisfying $\int_{0^+}\dd r/\omega(r)=\infty$. The assertion and the local integrability hypothesis are invariant under smooth changes of coordinates on compact neighborhoods.
\end{lemma}
\begin{proof}
On a fixed larger compact coordinate ball, the elementary bound $t^p\le(p/(ec))^p e^{ct}$ gives $\|\partial g\|_p\le C p$ for $p\ge2n$. The interior Morrey estimate with constant uniform for $p\ge2n$ gives $|g(z)-g(z')|\le C\|\partial g\|_p|z-z'|^{1-n/p}$ on a smaller ball. For clarity, uniformity follows by the usual ball-average proof, integrating $|\partial g(w)|/|w-z|^{n-1}$ over a ball of radius comparable to $|z-z'|$ and applying H\"older: the radial integral has denominator $n-(n-1)p'=(p-n)/(p-1)$, bounded positively below for $p\ge2n$. Apply the estimate to both points and a common ball average. Choosing $p=\max(2n,\log(1/|z-z'|))$ proves \eqref{eq:loglip168}. The stated integral diverges by elementary substitution. Smooth coordinate changes on smaller compact neighborhoods have bounded first and second derivatives and bounded positive Jacobians, so gradient norms are compared up to a fixed factor and bounded additive term, and the modulus is preserved up to constants.
\end{proof}

\begin{theorem}[Osgood accessibility of causal boundary endpoints]\label{thm:osgood168}
Let $(M,g)$ be a smooth time-oriented globally hyperbolic spacetime embedded isometrically in a continuous nondegenerate extension. Suppose in a smooth chart near a boundary point $p$ the extension coefficients have a common continuous nondecreasing modulus $\omega$, with $\omega(0)=0$ and $\int_{0^+}\dd r/\omega(r)=\infty$. If a future-directed future-inextendible $C^1$ regular causal curve in $M$ has extension limit $p$, then $p\in\partial^+\iota(M)$ in the smooth-timelike-accessibility sense, and the original curve is eventually below a future boundary graph at $p$. Thus this holds for every such endpoint when the extension gradient is locally exponentially integrable. The statement concerns accessibility and does not assert that all observers in the graph have the same reference boundary type.
\end{theorem}
\begin{proof}
We extend the deformation argument in \cite[Proposition 3.5]{SbierskiUnique} by replacing the Lipschitz error estimate by an Osgood comparison. An affine chart change to normalize the metric at $p$ only changes the modulus to $C\omega(Cr)$, preserving the divergent integral. In a relatively compact near-Minkowskian chart at $p$, reparametrize the causal tail by time $t\in[-T,0)$, so $\gamma(t)=(t,z(t))$ with $|z'|\le C$. The time vector is uniformly timelike and the future causal velocity $\gamma'$ has $g(\gamma',\partial_t)\le-c_0<0$ by compactness of the normalized future cone. All bounds are uniform on a slightly larger chart. For a fixed sufficiently large constant $D$ and $\epsilon>0$, solve
\[
 \frac{\dd k_\epsilon}{\dd\tau}=D\omega(k_\epsilon)+\epsilon,\qquad k_\epsilon(0)=0,\qquad \tau=-t.
\]
Separation of variables gives $\tau=\int_0^{k_\epsilon(\tau)}(D\omega(r)+\epsilon)^{-1}\dd r$. For every fixed small positive $a$ this integral up to $a$ tends to infinity as $\epsilon\downarrow0$, by monotone convergence and the Osgood hypothesis. Thus on $[0,T]$, both $k_\epsilon$ and $k_\epsilon'$ tend uniformly to zero. Write $\sigma_\epsilon(t)=(t-k_\epsilon(-t),z(t))$. The shift in position is $k_\epsilon$, and its tangent is $\gamma'+k_\epsilon'\partial_t$. Using the uniform cone bounds and the modulus,
\[
 \widetilde g(\dot\sigma_\epsilon,\dot\sigma_\epsilon)
 \le -2c_0 k_\epsilon'+C\omega(k_\epsilon)(1+k_\epsilon')^2
 \le -c_0\epsilon
\]
Indeed choose $D$ with $c_0D\ge4C$, then take $\epsilon$ so small that $0<k_\epsilon'\le1$. The modulus error is at most $c_0 D\omega(k_\epsilon)\le c_0 k_\epsilon'$, and the remaining negative term is at most $-c_0\epsilon$. The time component $1+k_\epsilon'$ is positive. In particular the displaced curve is uniformly timelike and still has endpoint $p$.

We give the two compactness arguments needed to keep the construction inside $\mathcal O$. In what follows a diamond is computed in $M$ and then embedded. It is compact, hence closed in the extension, by global hyperbolicity and the Hausdorff property.

\emph{The swept strip.} Choose $\epsilon$ small enough that the vertical segment from $\sigma_\epsilon(-T)$ to $\gamma(-T)$ lies in $\mathcal O$. Let $S(t,r)=(t-rk_\epsilon(-t),z(t))$ for $0\le r\le1$. If the strip first touches the complement at $t_*<0$, every point $S(t,r)$ with $t<t_*$ lies in the compact diamond from $\sigma_\epsilon(-T)$ to $\gamma(t_*)$. Indeed follow the displaced curve, ascend along the vertical to the original curve, and follow that curve up to $t_*$. All three pieces lie in the image. For each $r$ closedness puts $S(t_*,r)$ in the same diamond, a contradiction. A first contact exists if the strip ever leaves, by compactness of the parameter rectangle up to any offending time.

\emph{A smooth chord.} Fix this $\epsilon$. The shifted velocities are bounded, uniformly timelike, future directed and bounded away from zero. In a small convex coordinate box at $p$ their late values lie in a single closed convex cone
\[
 \{(v^0,v'): |v'|\le(1-\kappa)v^0,\ v^0\ge0\}
\]
whose nonzero vectors are timelike throughout the box. Indeed, first use the strict margin to obtain such a cone for the metric at $p$, then shrink the box by continuity. Integration puts the chords of the displaced tail, including chords to $p$, strictly inside the metric cones.

Write $a$ for a late fixed point on that tail. For a later point $b\ne p$ put $c_b(r)=(1-r)a+rb$. All of $c_b$ is in $\mathcal O$. To see this, slide the endpoint from $a$ to $b$ along the displaced curve. The parameters giving chords in the image form a nonempty open set by compactness of each chord. Every such chord lies in the fixed compact diamond from $a$ to $b$ by concatenation with the remainder of the displaced curve. The set is therefore closed as well.

Now fix $0<r<1$. The displacement $p-c_p(r)=(1-r)(p-a)$ is strictly timelike throughout the box. Hence for some $b_0$ sufficiently late the straight segments from $c_b(r)$ to $b_0$ are all future timelike for $b$ on the tail starting at $b_0$. To see the uniformity, the difference between $b_0-c_b(r)$ and $(1-r)(p-a)$ has norm at most $|b_0-p|+r|b-p|$. Its supremum over the remaining tail tends to zero for this fixed $r$. For $b=b_0$ the segment is part of the chord already treated. Slide $b$ forward. Whenever the segment lies in the image, it belongs to the fixed compact diamond from $a$ to $b_0$, since $[a,c_b(r)]$ is already inside. Openness and closedness again give the assertion for every $b$ before the limit. Thus $c_p(r)$ belongs to that same diamond. The argument applies separately to every $r<1$, without using a diamond with endpoint $p$.

The straight chord to $p$ now supplies a smooth crossing, timelike also at $p$. Choose the chart of \cite[Proposition~2.3 and Remark~2.6(2)]{SbierskiUnique} adapted to that crossing. Fix $r<1$ sufficiently close to one that $c_p([r,1])$ lies in this chart. For all late $b$, $c_b([r,1])$ lies there too and starts below the graph, by convergence to $c_p(r)$. Being in the image it cannot cross the graph. This puts the displaced tail below the graph. Each joining vertical of the swept strip lies in the image and the entire joining segment tends to $p$, so the original tail is also below the graph. Lemma~\ref{lem:modulus168} gives the exponential case.
\end{proof}

\begin{corollary}[Sharpness within the exponential-power gradient scale]\label{cor:sharp168}
For the universal implication ``an endpoint of a future regular $C^1$ causal curve of a globally hyperbolic smooth spacetime is a timelike-accessible future boundary point'', the threshold among the gradient conditions $\exp(c|\partial\widetilde g|^\alpha)\in L^1_{\loc}$ is $\alpha=1$: all $\alpha\ge1$ imply the conclusion, while even the simultaneous satisfaction of every $0<\alpha<1$ does not suffice. The counterexample may be chosen to be a four-dimensional smooth vacuum spacetime with compact positive-area screen cuts and genuine reference tidal blow-up.
\end{corollary}
\begin{proof}
For $\alpha\ge1$ exponential-power integrability implies local exponential integrability with a suitable positive constant, so Theorem~\ref{thm:osgood168} applies. Theorem~\ref{thm:corner168} supplies the counterexample, with tidal blow-up verified in Remark~\ref{tidal}.
\end{proof}

\section{A sharp Orlicz criterion for causal accessibility}\label{sec:advance169}
Sharp continuity estimates for Sobolev spaces built on rearrangement-invariant norms, including Orlicz norms, are studied by Cianchi and Randolfi \cite{CR}. For the geometric application we need a modulus whose reciprocal has divergent integral. We derive a sufficient modulus directly, without a doubling hypothesis, and establish necessity for universal accessibility by a separate spacetime construction.

\subsection{The growth criterion and the metric modulus}
A Young function $\Phi:[0,\infty)\to[0,\infty)$ will be taken continuous, convex, with $\Phi(0)=0$, strictly increasing for sufficiently large arguments and unbounded. Its inverse below is used only in that strictly increasing range. Define
\begin{equation}\label{eq:orliczcriterion169}
 \Theta(s)=\Phi^{-1}(e^s),\qquad
 I_\Phi=\int_{s_0}^\infty\frac{\dd s}{\Theta(s)}.
\end{equation}
The choice of sufficiently large $s_0$ does not affect convergence. A local Orlicz derivative hypothesis means $\int_K\Phi(c_K|\partial\widetilde g|)\dd z<\infty$ for some $c_K>0$ on each relatively compact coordinate set $K$. This definition is invariant under smooth coordinate changes, by the bounded coordinate Jacobians, the metric bounds, and convexity (use a smaller $c_K$ to absorb bounded additive terms). More explicitly, on a compact overlap the weak chain and product rules give $|D\widetilde g_{\rm new}|\le C(1+|D\widetilde g_{\rm old}|)$ after composition. Convexity bounds the new modular at scale $c$ by half the sum of $\Phi(2Cc)$ and $\Phi(2Cc|D\widetilde g_{\rm old}|)$. A finite cover and the minimum of the admissible scales suffice. This also proves chart invariance of the stronger all-scale condition below.

\begin{lemma}[Equivalent growth tests]\label{lem:growth169}
One has
\begin{equation}\label{eq:logyoung169}
 I_\Phi=\infty\quad\Longleftrightarrow\quad
 \int_{t_0}^\infty \frac{\log\Phi(t)}{t^2}\dd t=\infty.
\end{equation}
\end{lemma}
\begin{proof}
Choose $t_0$ in the strictly increasing range with $\Phi(t_0)>1$. Put $L(t)=\log\Phi(t)$. The substitution $s=L(t)$, valid by local absolute continuity and strict monotonicity, and integration by parts give
\[
 \int_{L(t_0)}^{L(T)}\frac{\dd s}{\Theta(s)}
 =\int_{t_0}^T\frac{L'(t)}t\dd t
 =\frac{L(T)}T-\frac{L(t_0)}{t_0}+\int_{t_0}^T\frac{L(t)}{t^2}\dd t.
\]
If the last integral diverges, the nonnegative boundary term cannot prevent divergence. Conversely, if it is finite, monotonicity gives $L(T)/T\le 2\int_T^{2T}L(t)t^{-2}\dd t\to0$. This proves the equivalence.
\end{proof}

\begin{theorem}[Orlicz--Osgood accessibility]\label{thm:orliczpositive169}
Let the extension dimension be $n\ge2$. Assume $\Phi(t)\ge c t^{p_0}$ for all sufficiently large $t$, for some $p_0>n$, and $I_\Phi=\infty$. Every continuous nondegenerate Lorentz metric satisfying the local Orlicz derivative hypothesis has a local Osgood modulus. Consequently every future-directed future-inextendible regular $C^1$ causal curve in a smooth globally hyperbolic original spacetime with a limit in such an extension has a timelike-accessible future boundary endpoint and is eventually below a future boundary graph, in the sense of Theorem~\ref{thm:osgood168}.
\end{theorem}
\begin{proof}
Work in a coordinate ball with closure in the chart, and subsequently use a smaller concentric ball. Write $f$ for one metric coefficient. Convexity and the Orlicz hypothesis give a constant $\lambda>0$ such that $\int\Phi(|\partial f|/\lambda)\dd z\le1$ on the larger ball. For any Euclidean ball $B_\rho$ there, Jensen's inequality gives
\[
 \frac{1}{|B_\rho|}\int_{B_\rho}|\partial f|\dd z\le \lambda\Phi^{-1}(C\rho^{-n}).
\]
For all small $\rho$ the argument lies in the strictly increasing range. The $L^1$ Poincar\'e inequality and comparison of averages on concentric balls of radii $\rho$ and $\rho/2$ give a difference at most $C\lambda\rho\Phi^{-1}(C\rho^{-n})$. Telescoping to the point value (using continuity) and comparing the two radius-$r$ averages with a common radius-$3r$ ball, we obtain, for $r=|z-z'|$ small,
\begin{equation}\label{eq:orliczmod169}
 |f(z)-f(z')|\le C\lambda\int_0^{C'r}\Phi^{-1}(C''t^{-n})\dd t.
\end{equation}
Indeed each dyadic term $\rho\Phi^{-1}(C\rho^{-n})$ is bounded by twice the integral over $[\rho/2,\rho]$ by monotonicity. The initial comparison of averages has the same bound. The integral is finite and tends to zero at the origin by the assumed power lower bound on $\Phi$.

We verify the Osgood condition without an assumption on the doubling of $\Theta$. Write $\ell=\log(1/r)$ and split the integral on the right of \eqref{eq:orliczmod169} at $t=r^{1+A}$, where $A>n/(p_0-n)$. On the part above that splitting point its integrand is bounded by $\Theta(C_1\ell)$ for a fixed $C_1>0$ and all small $r$. On the smaller part use $\Phi^{-1}(C''t^{-n})\le C t^{-n/p_0}$ to obtain the bound $C r^{(1+A)(1-n/p_0)}=O(r)$. Consequently the continuous nondecreasing modulus given by the right side of \eqref{eq:orliczmod169}, with constants enlarged to cover all metric coefficients, satisfies
\[
 0<\omega(r)\le Cr(1+\Theta(C_1\log(1/r))).
\]
Its Osgood integral diverges because $\Theta(s)\to\infty$ and $I_\Phi=\infty$. Apply Theorem~\ref{thm:osgood168} to this modulus. This last step uses global hyperbolicity of the original spacetime, not that of the extension.
\end{proof}

\subsection{A fixed singular vacuum solution realizes the opposite direction}
The converse can be obtained without any power lower bound on the Young function. In fact a single extension can meet countably many prescribed Orlicz conditions whose integrals in \eqref{eq:orliczcriterion169} converge. The reference metric is fixed throughout the construction.

\begin{theorem}[Simultaneous Orlicz corner compression]\label{thm:orlicznegative169}
Fix any $s>1$ and the four-dimensional globally hyperbolic vacuum metric \eqref{eq:rosen168}. Let $(\Phi_j)_{j\ge1}$ be any countable nonempty family of Young functions with $I_{\Phi_j}<\infty$ for all $j$ (a finite family is included by repetition). There is a single smooth isometric embedding into a continuous nondegenerate extension with weak first derivatives such that for every compact coordinate set $K$,
\begin{equation}\label{eq:allorlicz169}
 \int_K\Phi_j(c|\partial\widetilde g|)\dd z<\infty
 \qquad\text{for every }j\ge1\text{ and every }c>0.
\end{equation}
All constant-$u$, fixed-angle future null geodesics at the singular face, and the bounded-$u$ timelike geodesics described in Theorem~\ref{thm:corner168}, have extension limits at corners that are not timelike-accessible future boundary points. The original vacuum curvature singularity is unchanged. No field equation is imposed on the added region.
\end{theorem}
\begin{proof}
Write $\Theta_j(t)=\Phi_j^{-1}(e^t)$, choose $1<d<s$, and use $\ell=\log(1/x)$ as in Section~\ref{sec:advance168}. For large $\ell$ set
\[
 a_j(\ell)=\min\{\ell^d,\Theta_j(\ell/4)\}.
\]
The integral of $1/a_j$ on a sufficiently late interval is finite: its integrand is bounded by $\ell^{-d}+1/\Theta_j(\ell/4)$. Each $a_j$ is positive and nondecreasing there. For each finite $k\ge1$, $a^{(k)}=k^{-1}\min_{1\le j\le k}a_j$ also has integrable reciprocal on a sufficiently late interval. Choose $L_k$ inductively beyond the inverse-function thresholds of the first $k$ functions, with $L_k\to\infty$, $L_{k+1}>L_k+2$ and
\[
 \int_{L_k}^\infty\frac{\dd\ell}{a^{(k)}(\ell)}\le2^{-k}.
\]
Define $a_*(\ell)=a^{(k)}(\ell)$ on $[L_k,L_{k+1})$, extending positively and locally bounded above and away from zero at earlier $\ell$. Then $\int^\infty 1/a_*<\infty$, $a_*\le \ell^d$ on the late interval, and for each fixed $j$, $a_*(\ell)/\Theta_j(\ell/4)\to0$. This diagonal construction need not have any uniform derivative estimates before smoothing.

Take a nonnegative smooth kernel $\eta_0$ of integral one supported in $(1,2)$ and let
\[
 A(\ell)=\int_1^2\eta_0(t)a_*(\ell-t)\dd t.
\]
It is smooth and positive. Convexity of $z\mapsto1/z$ and Fubini give $\int^\infty A^{-1}\dd\ell<\infty$. Indeed, for large $L$,
\[
 \int_L^\infty A(\ell)^{-1}\,\dd\ell
 \le \int_1^2\eta_0(t)\int_{L-t}^\infty a_*(v)^{-1}\,\dd v\,\dd t
 \le \int_{L-2}^\infty a_*(v)^{-1}\,\dd v.
\]
Differentiation falls on the smooth kernel. For each integer $r\ge0$,
\[
 |A^{(r)}(\ell)|\le \|\eta_0^{(r)}\|_1
 \sup_{\ell-2\le z\le\ell-1}a_*(z).
\]
In particular
\begin{equation}\label{eq:smoothenvelope169}
 |A^{(r)}(\ell)|\le C_r\ell^d,\qquad
 \frac{|A^{(r)}(\ell)|}{\Theta_j(\ell/4)}\longrightarrow0
 \quad\text{for every fixed }j,r.
\end{equation}
In detail, write $k(z)$ for the block index at $z$ and $N_\ell=\min_{\ell-2\le z\le\ell-1}k(z)$. Once $N_\ell\ge j$, we have
\[
 a_*(z)\le k(z)^{-1}\Theta_j(z/4)
 \le N_\ell^{-1}\Theta_j(\ell/4)
 \qquad (\ell-2\le z\le\ell-1).
\]
Since $N_\ell\to\infty$, this proves the limit even across block boundaries. Smoothing on the left is important here, since no upper bound on $\Theta_j((\ell+1)/4)/\Theta_j(\ell/4)$ is assumed.

Set $h(x)=xA(\log(1/x))$, smoothly and positively defined for the entire original open interval. Use exactly the coordinate map and taper of Theorem~\ref{thm:corner168}, now with
\[
 P=u h(x),\qquad W=-\int_0^x\frac{\dd t}{h(t)}
 =-\int_\ell^\infty\frac{\dd q}{A(q)},\qquad
 H(P,W)=-2h(x)h'(x)\eta(P/h(x)),
\]
where $\eta$ equals its argument on $[-1,1]$ and is smoothly supported in $[-2,2]$. The finite integral of $1/A$ ensures that $W$ has a finite terminal value zero. The base metric is $-2\dd P\dd W+H\dd W^2$ with determinant $-1$, and the screen is $G(x(W))$. For $W\ge0$ take $H=0$ and screen $\gamma_0$. Positivity and nondegeneracy hold as before. The embedding of the entire finite original null product is a diffeomorphism onto the cusp $|P|<h(x(W))$ (with the same angular coordinates), and the restriction of the continued metric there is the original one.

Here are the estimates including the added region. Primes on $A$ denote $\ell$ derivatives. We have $h'=A-A'$, $h''=-(A'-A'')/x$. Thus $hh'=O(x\ell^{2d})\to0$, proving continuity of the base component. On the support $|P|\le2h$,
\[
 |\partial_P H|\le C(|A|+|A'|),\qquad
 |\partial_W H|\le Ch((h')^2+h|h''|)\le Cx\ell^{3d}.
\]
Off that support these derivatives vanish. The screen derivative is bounded by $C A(\ell)\ell^{-s}=O(\ell^{d-s})$, by the screen estimate in Section~\ref{sec:advance168}, and all angular derivatives are bounded in regular torus charts. The screen and the base therefore have matching continuous traces at $W=0$; the local integrability proved below gives precisely the weak derivatives, by integration by parts on the two sides and passage to the limit. The smoothing of $a_*$ ensures that the coordinate map is smooth at every point with $x>0$.

For each fixed $j$ and $c>0$ (the terminal interval may depend on both), \eqref{eq:smoothenvelope169} implies that on the shrinking support of $\partial_P H$ the full derivative satisfies $c|\partial\widetilde g|\le\Theta_j(\ell/4)$ for all sufficiently large $\ell$. The other terms are bounded and $\Theta_j(\ell/4)\to\infty$, so this bound also absorbs their contributions on the support. Since $\dd W=-\dd x/h(x)$, the volume of this support in a transverse slice contributes at most $4\dd x$ times the angular volume. Its Orlicz integral is therefore bounded on the late part by
\[
 C\int^\infty e^{-\ell}\Phi_j(\Theta_j(\ell/4))\dd\ell
 = C\int^\infty e^{-3\ell/4}\dd\ell<\infty.
\]
Away from the support the gradient is bounded; away from the terminal interval all functions are smooth and locally bounded. This proves \eqref{eq:allorlicz169} and local integrability of the weak derivatives (any unbounded convex Young function has a linear lower bound eventually).

Finally $A(q)\le Cq^d$ implies $|W(x)|\ge c\ell^{1-d}$. Consequently on the entire original image
\[
 \frac{|P|}{|W|}\le C e^{-\ell}\ell^{2d-1}\longrightarrow0.
\]
The causal geodesics and their endpoint limits are exactly as in Theorem~\ref{thm:corner168}. A smooth timelike crossing of any such corner is impossible, since the limiting metric there is $-2\dd P\dd W+\gamma_0$ and its timelike tangent would have nonzero $P,W$ components. This establishes the claimed counterexample to universal causal accessibility. The reference solution was never changed, so neither its vacuum property nor its original shear divergence depends on the prescribed family.
\end{proof}

\begin{corollary}[Sharp growth classification in dimension four]\label{cor:sharp169}
In the class of Young functions which dominate some power $t^{p_0}$ with $p_0>4$, the local Orlicz gradient condition universally guarantees causal endpoint accessibility for smooth globally hyperbolic four-dimensional Lorentz spacetimes if and only if
\[
 \int^\infty\frac{\log\Phi(t)}{t^2}\dd t=\infty.
\]
The negative direction, on the same four-dimensional singular vacuum solution for every convergent growth test, does not require the power lower bound. The classification uses Theorem~\ref{thm:osgood168} in its positive direction; it is not a classification of possible weak extensions satisfying the vacuum equations on both sides.
\end{corollary}
\begin{proof}
Combine Lemma~\ref{lem:growth169} and Theorems \ref{thm:orliczpositive169} and \ref{thm:orlicznegative169}. The counterexample meets even the stronger condition with every scaling constant, so the distinction between local Luxemburg membership and all-scale membership cannot repair accessibility in the convergent case.
\end{proof}

\subsection{Consequences beyond the exponential-power scale}
For example let $\Phi$ agree, for sufficiently large $t$, with
\[
 \exp\!\left(\frac{t}{(\log t)^b(\log\log t)^c}\right),
\]
where $b,c$ are fixed real numbers; it can be modified on a bounded interval to be a Young function (the displayed function is eventually increasing and convex). It dominates every finite power. By \eqref{eq:logyoung169} the growth criterion reduces to the classical integral $\int^\infty\dd t/[t(\log t)^b(\log\log t)^c]$. Accessibility is universal precisely when $b<1$, or $b=1$ and $c\le1$. It fails when $b>1$, or $b=1$ and $c>1$. In particular a gradient condition of order $\exp(t/(\log t\log\log t))$, much weaker than exponential integrability, still suffices. More generally if the denominator is the product of finitely many iterated logarithms, all to power one except the last to power $b$, the threshold is exactly $b=1$, with accessibility at equality. This follows by successive substitutions in the same integral, rather than by an iteration of metric estimates.

The simultaneous construction also produces one corner extension satisfying every finite Sobolev power, all subexponential-power conditions of Section~\ref{sec:advance168}, and every prescribed growth $\exp(t/(\log t)^{1+\epsilon})$ with $\epsilon>0$ (use a countable sequence $\epsilon\downarrow0$ and monotonic comparison for the other exponents). It cannot satisfy a divergent-test condition of Corollary \ref{cor:sharp169}, since the causal corner is not accessible. Thus the accessibility distinction depends on the entire Orlicz growth test, not just an exponent in one chosen scale.

\section{The connection energy required to leave a null face}\label{sec:advance170}
The corner examples show that high finite Sobolev regularity does not make every causal endpoint timelike-accessible. Here we address the distinct confinement problem \emph{after} a timelike boundary graph has been obtained. A genuine timelike crossing at a single point supplies a small interior causal diamond in the candidate chart. If essentially all of its nearby vertical observers evade the interior singular face, they must traverse a fixed tangential optical-coordinate gap in a chart-time interval tending to zero. The finite-segment momentum estimate makes this expensive in connection energy. The resulting measure-density obstruction controls the size of the entire set of remaining accessible anchors, including at the square-integrable-connection exponent. It does not assume a continuous transition map between the two boundary structures.

\subsection{Protected full-cut collars and a finite-segment estimate}
Work in spacetime dimension $n\ge3$, with a reference double-null collar $\mathscr C=I\times(V_0,0)\times F$ in the smooth original spacetime, where $I$ is an open interval and $F$ is a compact smooth $(n-2)$-manifold without boundary. Use
\begin{equation}\label{eq:protected170}
 g=-2a\dd u\dd V+\gamma_{AB}(\dd y^A-\beta^A\dd V)(\dd y^B-\beta^B\dd V),
\end{equation}
with $u,V$ increasing to the future. For every compact $u$ interval interior to $I$ and sufficiently late $V$ band, assume $a,a^{-1},\gamma,\gamma^{-1},\beta$ are bounded relative to a fixed smooth angular metric.

Put $K=-\nabla V$, $L=-a\nabla u$, so $g(K,L)=-1$, $L(V)=1$, $K(u)=a^{-1}$ and $K(V)=L(u)=0$. Denote the screen bundle $\ker\dd u\cap\ker\dd V$ by $\mathcal H$, with its positive definite metric and its projected metric connection $D$. Let $B_0,C_0$ be the symmetric screen endomorphisms corresponding to $g(\nabla_X K,Y)$ and $g(\nabla_X L,Y)$, respectively, for $X,Y\in\mathcal H$. Thus $C_0$ is the transverse null second fundamental form. Since $K$ is the gradient of an optical function, $\nabla_K K=0$. There are a scalar $\alpha$ and screen vectors $\tau,\theta$ such that
\begin{equation}\label{eq:frame164}
\begin{aligned}
 \nabla_X K&=\langle\tau,X\rangle K+B_0 X,&
 \nabla_X L&=-\langle\tau,X\rangle L+C_0 X,\\
 \nabla_L K&=\alpha K-\tau,&\nabla_K L&=\theta,&\nabla_L L&=-\alpha L.
\end{aligned}
\end{equation}

The first line follows from the definitions and the null normalizations. Symmetry of the Hessian of $V$ gives the screen component $-\tau$ of $\nabla_L K$; $L$ is proportional to a null gradient and hence pregeodesic, which gives the last equality by differentiating $g(K,L)=-1$. No commutation assumption on the two null flows is made.
Here $K=a^{-1}\partial_u$, $L=\partial_V+\beta^A\partial_{y^A}$ and $\alpha=-L\log a$, since $-a^{-1}L$ is a null gradient. In this section we require
\begin{equation}\label{eq:upper170}
 |B_0|+|\tau|+|\theta|+|K\log a|+|D_{\mathcal H}\log a|\le C,
 \qquad |C_0|\le H(V),\quad H\in L^1(V_1,0),
\end{equation}
where $V_1>V_0$ is a regular starting cut and the constants and envelope can depend on the subcollar. No bound on $L\log a$ is imposed. As before, full cuts can be treated by finitely many angular charts.

We impose two order hypotheses. Each late open strip $(u_-,u_+)\times(V_1,0)\times F$ used below, with $[u_-,u_+]\Subset I$, is causally convex in the original spacetime. Thus any original causal curve whose endpoints lie in the strip remains in it. When a cut itself is used as an endpoint we work in a slightly larger strip. Moreover, if a future timelike curve in the original spacetime starts with $u_-<u<u_+$, $V_1<V<0$, where $[u_-,u_+]\Subset I$, it cannot leave that subcollar during its interior evolution except by reaching $u=u_+$. In particular $V=0$ is an actual reference boundary, not a regular interior surface through which the curve may continue inside the original spacetime. The compact full angular cut eliminates artificial angular exits. We call a collar with these order properties and the stated uniform metric and shift bounds \emph{protected}. We list derivative hypotheses separately. These conditions hold for a full double-null product with global optical functions and a genuine terminal null face; they also hold for subrectangles of a future-invariant such product cut off by a later upper null side. They are not assertions about a general black-hole exterior or about a patch of an incomplete angular chart.

\begin{lemma}[Uniform finite-segment momentum comparison]\label{lem:segment170}
Under \eqref{eq:protected170}--\eqref{eq:upper170}, consider a relatively compact continuous future graph chart in an arbitrary extension. On its original image put $T=\lambda^{-1}\partial_t$, $\lambda=\sqrt{-g(\partial_t,\partial_t)}$. Along any vertical segment $[t_0,t_1]$ remaining in a fixed compact-$u$ late reference subcollar, one has
\begin{equation}\label{eq:segment170}
 (\partial_t u+\partial_t V)(t_1)
 \le C(\partial_t u+\partial_t V)(t_0)
 \exp\left(C\int_{t_0}^{t_1}|\Gamma(t,z)|\dd t\right).
\end{equation}
Here $\Gamma$ denotes the connection in the candidate chart. The constant is independent of the initial reference momenta, the final value of $V$, and the length of the segment.
\end{lemma}
\begin{proof}

Write $T=\bar bK+bL+w$; then $2b\bar b=1+|w|^2$, $b=T(V)$ and $\bar b=aT(u)$. In particular $|w|\le b+\bar b$. Put $A_T=\nabla_TT$. Since $A_T\perp T$, only the rest-space projections $K-bT$ and $L-\bar bT$ enter its pairings. Their norms are $b$ and $\bar b$ respectively. Equations \eqref{eq:frame164}, the differentiation of the two inner products, and $|g(K,A_T)|\le b|A_T|$, $|g(L,A_T)|\le\bar b|A_T|$ give
\begin{align*}
 T\log b&=\alpha b+2\langle\tau,w\rangle-\frac{\langle B_0w,w\rangle}{b}-b^{-1}g(K,A_T),\\
 T\log\bar b&=-\alpha b-\langle\theta+\tau,w\rangle-\frac{\langle C_0w,w\rangle}{\bar b}-\bar b^{-1}g(L,A_T).
\end{align*}

The terms $\alpha b$ and $-\alpha b$ cancel on passing to $\log(ab)$ and $\log(\bar b/a)$, respectively, since $T\log a=\bar b K\log a+bL\log a+w(\log a)$. Now use $|w|^2/b\le2\bar b$, $|w|^2/\bar b\le2b$ and \eqref{eq:upper170}. We obtain
\[
 |T\log(ab)|+|T\log(\bar b/a)|
 \le C\bigl(T(u)+T(V)+H(V)T(V)+|A_T|\bigr).
\]
The first three terms have uniformly bounded proper-time integrals on each such segment, by monotonicity of the optical functions and integrability of $H$. The continuous metric and its inverse are uniformly bounded in the candidate chart, and $\lambda$ is bounded above and below. Metric compatibility and the formula for $\nabla_T T$ give $|A_T|\dd\tau\le C|\Gamma|\dd t$ there (as in Lemma~\ref{lem:accel}). The logarithm arguments are $a\,\partial_t V/\lambda$ and $\partial_tu/\lambda$. Integrate the logarithmic inequalities, use the bounds on $a,\lambda$, and add the two momentum estimates. This yields \eqref{eq:segment170}. No terminal trace or finite acceleration assumption on an exceptional anchoring curve is used in the finite-segment calculation.
\end{proof}

\subsection{A quantitative localization alternative}
Let $D=\{(t,z):z\in B,\ t_0<t<f(z)\}$ be the below-graph part of a relatively compact future boundary chart, with locally achronal Lipschitz graph $t=f(z)$, uniformly timelike $\partial_t$, and uniform cone comparison. A \emph{localized crossing} means a positive Lebesgue measure set of base labels whose verticals eventually stay in a common compact interior $u$ strip and tend to $V=0$. An \emph{accessible singular anchor} means a point $P=(t_P,z_P)$ in the interior of that graph for which there is a future timelike curve $\gamma$ eventually in $D\cap\iota(\mathscr C)$ extending as a regular $C^1$ timelike curve up to $P$ in the candidate chart, and satisfying in the reference collar
\begin{equation}\label{eq:anchor170}
 u(\gamma(t))\longrightarrow u_*\in I,\qquad V(\gamma(t))\uparrow0.
\end{equation}
The curve is parametrized by candidate time $t$ near $P$, as is possible for a regular timelike crossing. This is stronger than merely having a causal limit point in the extension, but makes no claim of a differentiable extension of $\gamma$ in the reference coordinates. Define, for small $\delta>0$,
\begin{equation}\label{eq:eta170}
 q_1=\gamma(t_P-4\delta),\qquad q_2=\gamma(t_P-\delta),\qquad
 \eta_P(\delta)=u(q_2)-u(q_1)+V(q_2)-V(q_1).
\end{equation}
Thus $\eta_P(\delta)>0$ and $\eta_P(\delta)\to0$, with no assumed rate.

\begin{theorem}[Escape requires concentrated connection energy]\label{thm:escape170}
Assume the protected full-cut collar and \eqref{eq:upper170}. Let a relatively compact future graph chart of a continuous $W^{1,p}_{\loc}$ extension, $1\le p<\infty$, contain an accessible singular anchor $P$. Then either the chart contains a positive-measure family of vertical lines eventually staying in a compact interior $u$ subcollar and tending to $V=0$, or there exist constants $c,C,c_*>0$ (depending on $P$ and the chosen collar and chart but not on $\delta$) such that for all sufficiently small $\delta$,
\begin{equation}\label{eq:escape170}
 \int_{D\cap B_{\mathrm{Euc}}(P,C\delta)}|\Gamma|^p\dd t\dd z
 \ge c\,\delta^{n-p}\left[\log\frac{c_*}{\eta_P(\delta)}\right]^p.
\end{equation}
More quantitatively, there is a base ball $B_\delta$ of radius comparable to $\delta$, contained in the $C\delta$ neighborhood of $z_P$, such that the proportion of its vertical lines which can leave the protected subcollar through the upper $u$ cut is bounded above by
\begin{equation}\label{eq:fraction170}
 C\frac{\delta^{p-n}}{[\log(c_*/\eta_P(\delta))]^p}
 \int_{D\cap B_{\mathrm{Euc}}(P,C\delta)}|\Gamma|^p\dd t\dd z.
\end{equation}
Here the protected strip may be chosen with any fixed interior upper cut $u_+>u_*$ and lower cuts as in the proof. The escape fraction is measured from the common slab constructed below, and the estimate holds whether or not a localized crossing exists. The remaining lines have the required terminal localization. In particular for $p\ge n$ a single such anchor automatically produces a positive-measure localized family, indeed a proportion tending to one in these base balls.
\end{theorem}
\begin{proof}
Choose $u_-<u_*<u_+$ in $I$ and a late lower cut $V_1<0$. For sufficiently small $\delta$ the reference positions of $q_1,q_2$ lie in this protected subcollar and $u_+-u(q_2)\ge d_*>0$ with $d_*$ fixed. We first construct a common regular starting slab for a family of nearby vertical observers; we do not assume their velocities are comparable to that of the exceptional anchor.

In the candidate coordinates, $\gamma$ is $C^1$ up to $P$ with timelike endpoint tangent. Consequently a fixed small cone neighborhood of its time-normalized tangent is timelike in a sufficiently small coordinate neighborhood of $P$. Put $t_m=t_P-5\delta/2$ and let $z_m$ be the spatial component of $\gamma(t_m)$. For a sufficiently small constant $c_0>0$, the slab
\[
 S_\delta=[t_m-c_0\delta,t_m+c_0\delta]\times B_{c_0\delta}(z_m)
\]
is joined to $q_1$ from the past and to $q_2$ towards the future by straight coordinate timelike segments. This follows by taking the time-normalized directions of the two straight segments in the above cone; the time separations are bounded below by a fixed positive multiple of $\delta$, and the perturbations of the endpoints have size at most $2c_0\delta$. The cone margin is independent of small $\delta$. The two segments lie below the graph. Indeed a future timelike segment ending at a point below the graph cannot have met the graph in this neighborhood: append a vertical timelike segment from that endpoint to its graph point to contradict local achronality. Thus all the slab and connecting segments are in the original image. Causal convexity of the reference collar and monotonicity of $u,V$ on these segments give, throughout $S_\delta$,
\[
 u(q_1)\le u\le u(q_2),\qquad V(q_1)\le V\le V(q_2).
\]
In particular they lie within the protected subcollar.

Write $B_\delta=B_{c_0\delta}(z_m)$. For each vertical line with label $z\in B_\delta$, integrating $\partial_t(u+V)>0$ over its slab interval gives at most $\eta_P(\delta)$. At some time $t_z$ within that interval its speed therefore satisfies
\begin{equation}\label{eq:initial170}
 (\partial_t u+\partial_t V)(t_z,z)\le (2c_0\delta)^{-1}\eta_P(\delta).
\end{equation}
The time may depend on the line; no measurable choice of $t_z$ is needed, because the bounds below use integrals over the entire terminal slab. By the Lipschitz property of $f$ and $|z_m-z_P|=O(\delta)$, the remaining time from the beginning of the slab to $f(z)$ is at most $C\delta$. The entire cylinder of these terminal line portions is contained in $D\cap B_{\mathrm{Euc}}(P,C\delta)$ (with its upper graph excluded).

By Fubini, for almost every such $z$ the connection is integrable along the vertical line. Write
\[
 A_\delta(z)=\int_{t_m-c_0\delta}^{f(z)}|\Gamma(t,z)|\dd t.
\]
If the line does not leave the protected subcollar before its graph endpoint, then $u,V$ have finite limits by monotonicity. The angular causal inequality
\[
 |\dot y-\beta\dot V|_\gamma\le\sqrt{2a\dot u\dot V}
\]
and Cauchy--Schwarz on successive tails show that $y$ has a limit in $F$, using its compactness and the coefficient bounds. If the limiting $V$ were strictly negative, the limit would be an original smooth point: the $u$ interval is compactly contained in $I$ and the line remains above the regular lower cut. Continuity of the isometric embedding would contradict the fact that its graph endpoint is outside the original image. Thus all nonescaping lines tend to $V=0$ in the compact $u$ strip. If these lines have positive parameter measure, they supply the first alternative, after a countable restriction to a compact angular chart if needed. This uses actual angular convergence, not a continuation of the chart transition to the boundary.

For every escaping line the order hypothesis places its first exit at $u=u_+$. This cut is interior to a slightly larger coordinate strip. A hit strictly before the graph is stable under perturbation of the base label by smooth dependence on the regular segment and $\partial_tu>0$ at the hit. Thus the escaping set is relatively open and its complement measurable. Apply the finite-segment estimate \eqref{eq:segment170} from $t_z$ to the exit time, or to interior times increasing to it. Together with \eqref{eq:initial170} and the upper bound $C\delta$ on remaining time this implies on any escaping line
\[
 d_*\le u_+-u(t_z,z)
 \le C\eta_P(\delta)\exp(CA_\delta(z)).
\]
For small $\delta$ it follows that $A_\delta(z)\ge c\log(c_*/\eta_P(\delta))$. H\"older's inequality on the line, also valid in the $p=1$ form, gives
\[
 \int_{t_m-c_0\delta}^{f(z)}|\Gamma|^p\dd t
 \ge c\delta^{1-p}[\log(c_*/\eta_P(\delta))]^p.
\]
Integrate over the escaping labels in $B_\delta$. The inclusion in the Euclidean ball and $|B_\delta|\asymp\delta^{n-1}$ give \eqref{eq:fraction170} and, if there is no positive-measure nonescaping subfamily, \eqref{eq:escape170}. The estimates also hold when some individual line integrals are infinite. For $p\ge n$ the right side of \eqref{eq:fraction170} tends to zero by local $L^p$ integrability, $\eta_P\to0$, and $\delta^{p-n}\le1$ for small $\delta$. This proves the final assertion. No differential equation for the original matter, and no derivative of the reference lapse in the singular transverse direction, has been used.
\end{proof}

\subsection{Hausdorff measure of exceptional crossings}
\begin{theorem}[Codimension of unlocalized accessible anchors]\label{thm:codim170}
Assume \eqref{eq:upper170} on the protected collar. Suppose a graph in a continuous $W^{1,p}_{\loc}$ extension has no positive-measure localized crossing of any protected interior singular subcollar in the preceding setting. Let $\mathcal A$ be the set of its accessible singular anchors as defined by \eqref{eq:anchor170}. If $1\le p<n$, then
\begin{equation}\label{eq:codim170}
 \boxed{\ \mathcal H^{n-p}(\mathcal A)=0.\ }
\end{equation}
For $p\ge n$, $\mathcal A$ is empty. Here Hausdorff measure is computed in candidate coordinates (equivalently with any smooth auxiliary Riemannian metric locally). These conclusions are local in the candidate chart and hence hold on a countable collection of such charts.
\end{theorem}
\begin{proof}
For $p\ge n$ apply Theorem~\ref{thm:escape170}, using local inclusion into $W^{1,n}$ if $p=\infty$. For $p<n$ put $d=n-p>0$ and let $\nu$ be the finite measure $|\Gamma|^p\mathbf1_D\dd t\dd z$ on a relatively compact coordinate neighborhood (exhaust the graph by compact subneighborhoods if necessary). For each $P\in\mathcal A$, Theorem~\ref{thm:escape170} gives
\[
 \liminf_{r\downarrow0}\frac{\nu(B_{\mathrm{Euc}}(P,r))}{r^d}=+\infty.
\]
In fact substitute $r=C\delta$ in \eqref{eq:escape170}; the constants can depend on $P$ since the logarithm tends to infinity there. For completeness, for each $L>0$ and radius cutoff $\varepsilon>0$, the balls centered at $\mathcal A$ with $r<\varepsilon$ and $\nu(B(P,r))\ge Lr^d$ form a fine cover. Restrict to a smaller compact chart region so these balls stay in the finite-measure neighborhood. The standard $5r$ covering lemma selects a disjoint countable subfamily whose fivefold enlargements cover $\mathcal A$ there. Their $d$-dimensional covering cost is at most $10^d\nu(\text{neighborhood})/L$. Send $\varepsilon\downarrow0$ and then $L\to\infty$. This proves \eqref{eq:codim170} in outer Hausdorff measure, without a measurability assumption on $\mathcal A$. Countable exhaustion proves the general local statement.
\end{proof}

\begin{corollary}[Critical-dimensional families force localization]\label{cor:families170}
In four spacetime dimensions, under the optical and order hypotheses above, if there is an accessible singular anchor family of positive two-dimensional Hausdorff measure in a candidate $C^0\cap W^{1,2}_{\loc}$ graph, there is a positive-measure localized crossing of the singular face. It suffices that the graph contain a continuously embedded closed two-disc consisting of such anchors. For $p\ge3$ in place of $p=2$, a nonconstant continuous path of accessible singular anchors suffices. For $p\ge4$ a single accessible singular anchor suffices.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:codim170} proves the assertions about Hausdorff measure and a single anchor. For a continuous path the Hausdorff one-measure of its image is at least its diameter, since the distance from one of two distinct image points is Lipschitz and takes all values between zero and their distance. For an embedded disc use a closed square parametrization $e:[0,1]^2\to\mathcal A$. The images $E_i^0,E_i^1$ of the two opposite faces in coordinate direction $i$ are disjoint compact sets, with positive separation. The map from $e([0,1]^2)$ to $[0,1]^2$ with components
\[
 h_i(P)=\frac{\operatorname{dist}(P,E_i^0)}{\operatorname{dist}(P,E_i^0)+\operatorname{dist}(P,E_i^1)}
\]
is Lipschitz, and $h\circ e$ maps each opposite face into its corresponding face. For any interior target $a$ of the square it takes that value by the Poincar\'e--Miranda theorem (or Brouwer's fixed-point theorem applied to the coordinatewise clipped map $x\mapsto x+a-h(e(x))$). The image is compact and therefore the whole square. The Lipschitz inequality for Hausdorff measure now implies $\mathcal H^2(e([0,1]^2))>0$. Neither a smooth boundary embedding nor a nondegenerate induced boundary metric on this disc has been assumed.
\end{proof}

\section{Null propagation of exceptional anchors and a single-anchor obstruction}\label{sec:advance171}
The critical Hausdorff estimate of Section~\ref{sec:advance170} leaves open the possibility that a single genuine timelike anchor is hidden in a very small subset of the extension graph. Rather than assume that a two-dimensional reference screen extends as a disc, we use a different geometric object: the first-hit graph of a fixed outgoing optical cut. The transported screen label on that graph has a uniform Lipschitz bound, even when the coordinate change is highly boosted. Hausdorff nullity permits this label to extend across its missing set. The null generators with labels outside the image of that set then force future null propagation of the remaining accessible anchors. This gives single-anchor localization at a lower Sobolev exponent and a new restriction at Christodoulou regularity. The argument concerns a genuine timelike graph, not arbitrary causal corner limits.

\subsection{The first-hit graph and its screen projection}
Use the protected full-cut collar, optical hypotheses \eqref{eq:protected170}--\eqref{eq:upper170}, and causally convex compact subcollars of Section~\ref{sec:advance170}, in dimension $n\ge3$. In fact the screen argument below uses only the positive coefficient bounds, bounded shift, $|C_0|\le H(V)$ with $H\in L^1$, and the stated order properties. Write $m=n-1$. Use a relatively compact future graph chart $D=\{(t,z):z\in B,\ t_0<t<f(z)\}$ as there, shrinking to a convex base ball and a coordinate cylinder with a uniform cone comparison. The graph is disjoint from the original image and locally achronal. On sufficiently small such cylinders every future causal curve has strictly increasing coordinate time and satisfies $|\dd z/\dd t|\le C$.

\begin{lemma}[Vertical realization of a genuine anchor]\label{lem:vertical171}
Let $P=(f(z_*),z_*)$ be an accessible singular anchor in the sense of \eqref{eq:anchor170}. Then the vertical line through $z_*$ is itself a genuine timelike crossing, eventually contained in a protected compact interior subcollar, with the same limiting $u,V$ coordinates and angular label as the anchoring curve.
\end{lemma}
\begin{proof}
Choose a compact $u$ interval with the limiting $u_*$ strictly in its interior and a late lower $V$ cut. A sufficiently late tail of the given $C^1$ timelike anchoring curve lies in the subcollar. Choose an earlier point $q$ of this tail. By the timelike endpoint tangent, for $t<f(z_*)$ sufficiently close to $f(z_*)$, there is a timelike path in the chart from $q$ to $(t,z_*)$. For example take $q$ late enough that the straight segment from $q$ to $P$ lies in a fixed strict timelike cone; small endpoint perturbations preserve this property. The point $(t,z_*)$ is also timelike before sufficiently late points of the anchoring curve, by continuity and strict timelikeness of the vertical direction. These chart timelike segments lie below the graph: otherwise a first intersection with the graph, followed by the segment to an interior endpoint and its vertical continuation to the graph, contradicts local achronality. They are thus original timelike curves. Causal convexity traps the intermediate vertical point in the subcollar, with optical coordinates between those of $q$ and the later anchoring point. The same argument works with $q$ arbitrarily late. This proves the two optical limits. Along an original causal curve in a compact subcollar the angular inequality gives, for its endpoints,
\[
 d_F(y_1,y_2)\le C\big(\sqrt{(u_2-u_1)(V_2-V_1)}+V_2-V_1\big),
\]
where $d_F$ comes from a fixed smooth angular metric. This follows by integrating $|\dot y-\beta\dot V|_\gamma\le\sqrt{2a\dot u\dot V}$ and applying Cauchy--Schwarz. It gives angular convergence and identifies the two angular limits. The vertical line extends smoothly as a timelike curve in the candidate coordinates.\end{proof}

Fix a common initial chart time $T_0$ and a base ball $B$ such that the entire initial section belongs to the protected subcollar, with $u_-<u<U<u_+$ and $V_1<V<0$, for a fixed interior cut $U$. We use only chart portions above $T_0$; $T_0<f(z)$ on the base. Such a section with $U>u_*$ is available around any anchor by Lemma~\ref{lem:vertical171}, after shrinking. Define
\[
 E_U=\{z\in B:\text{the vertical line reaches }u=U\text{ before } f(z)\},\qquad Z_U=B\setminus E_U,
\]
where the first hit is taken before leaving the subcollar. Every vertical line in $Z_U$ remains in the subcollar: it cannot reach the upper exit $u_+>U$ without first reaching $U$. The optical coordinates have limits with $u_\infty\le U$, and the preceding angular inequality gives an angular limit. If $V_\infty<0$, these limits would be a smooth original point and hence the graph point could not be outside the original image. Thus $V_\infty=0$. In particular all graph points over $Z_U$ are accessible singular anchors, including those for which $u_\infty=U$. The set $E_U$ is open and its first-hit function $h_U:E_U\to\mathbb R$ is smooth, by strict positivity of $\partial_tu$ in the original image and the implicit function theorem.

\begin{lemma}[Lipschitz first-hit and screen-label extension]\label{lem:hit171}
Suppose $\mathcal H^{n-2}(Z_U)=0$ in the base ball. Then $h_U$ has a Lipschitz extension to $B$, with $h_U=f$ on $Z_U$. There is a map $Y_U:B\to F$ that is Lipschitz for a fixed smooth angular metric and agrees on $E_U$ with the transported angular label of the first-hit point on $u=U$. Its restriction to $E_U$ is a smooth submersion, and
\begin{equation}\label{eq:nullimage171}
 \mathcal H^{n-2}(Y_U(Z_U))=0.
\end{equation}
The screen-label Lipschitz bound is independent of the candidate observer boost.
\end{lemma}
\begin{proof}
Two first-hit points on $u=U$ cannot be joined by an original timelike path inside the protected subcollar, since $u$ is strictly increasing on such paths. If their chart time separation exceeds a fixed constant times their spatial separation, the straight chart segment is timelike by cone comparison. It remains below the graph by the argument in Lemma~\ref{lem:vertical171}, and is contained in the protected subcollar by its causal convexity. This contradiction gives a common Lipschitz bound for $h_U$ on $E_U$. The set $E_U$ is dense because its complement is $\mathcal H^{n-2}$-null. The continuous extension satisfies $T_0\le h_U\le f$. If $z\in Z_U$ and $h_U(z)<f(z)$, the corresponding point on its vertical line lies in the smooth original subcollar (also when $h_U(z)=T_0$). The approximating hit points would have $u=U$ at this limit by smooth coordinate continuity, whereas this vertical line has $u<U$ at every interior time. Hence $h_U=f$ on $Z_U$.

On the fixed reference hypersurface $u=U$ transport angular coordinates by the generators $L=\partial_V+\beta^A\partial_{y^A}$. Let $\Phi_V:F\to F$ denote the angular flow from the regular cut $V_1$ to $V$, and put $Y=\Phi_V^{-1}(y)$. The angular metric in these transported coordinates is $k_V=\Phi_V^*\gamma(U,V)$, and the null hypersurface metric is exactly $k_V(\dd Y,\dd Y)$. The optical deformation equation gives
\[
 |\partial_V k_V(X,X)|\le 2 H(V)k_V(X,X)
\]
for fixed transported vectors $X$. Gr\"onwall and $H\in L^1$ imply uniform two-sided comparison of $k_V$ with $k_{V_1}$ throughout the collar. The flows exist up to every interior $V$ by smoothness and compactness of the full cut. This comparison proves the required uniform bound for the derivative of the inverse angular-label map in the screen norm, without a separate bound on derivatives of the shift.

On $E_U$ define $Y_U(z)$ as the value of $Y$ at $(h_U(z),z)$. For $v\in T_zB$ the vector $X=(\dd h_U(v),v)$ is tangent to the hit hypersurface. Its reference Lorentz square is $k_V(\dd Y_U(v),\dd Y_U(v))$. Since the candidate metric is bounded and $h_U$ is Lipschitz, this square is at most $C|v|^2$. Therefore $|\dd Y_U|\le C$ on $E_U$. The rank equals $n-2$ there because the first-hit map is a local smooth coordinate parametrization of the null hypersurface and $Y$ is its smooth generator projection.

We justify the Lipschitz conclusion across the missing set, rather than infer it from the derivative bound on a possibly disconnected domain. For $x,y\in E_U$, almost every intermediate point $w$ in a small ball around the midpoint of the segment $[x,y]$ can be joined to $x$ and $y$ by straight segments that miss $Z_U$. Indeed the radial projection of $Z_U$ about either endpoint onto the unit sphere in $\R^m$ has zero $\mathcal H^{m-1}$ measure: restrict to countably many annuli away from that endpoint, where radial projection is Lipschitz. The union of rays with these directions has zero $m$-dimensional measure. Thus the two-segment path lies in $E_U$, and its length can be made arbitrarily close to $|x-y|$; the convexity of $B$ keeps it inside $B$. Integrating the derivative bound gives $d_F(Y_U(x),Y_U(y))\le C|x-y|$. Completeness of the compact angular metric and density of $E_U$ give the unique Lipschitz extension. The Lipschitz inequality for Hausdorff measure proves \eqref{eq:nullimage171}.\end{proof}

\subsection{Propagation along a candidate boundary null curve}
\begin{theorem}[Null propagation from a Hausdorff-null missing set]\label{thm:propagate171}
In the setting of Lemma~\ref{lem:hit171}, let $Z_U$ be nonempty. From every graph point $P=(f(z_*),z_*)$, $z_*\in Z_U$, there issues a nonconstant locally Lipschitz future causal curve contained in the graph over $Z_U$. More precisely, for some $\epsilon>0$ it can be parametrized as
\begin{equation}\label{eq:path171}
 \lambda(s)=(f(z_*)+s,z(s)),\qquad 0\le s\le\epsilon,\quad z(0)=z_*,\quad z(s)\in Z_U.
\end{equation}
It is null almost everywhere and $Y_U(z(s))=Y_U(z_*)$. In particular $\mathcal H^1(\lambda([0,\epsilon]))\ge\epsilon$ in Euclidean chart distance. Every connected component of $Z_U$ has closure meeting the boundary of the base ball. No extension of the original angular action or of a boundary diffeomorphism is assumed.
\end{theorem}
\begin{proof}
Take $z_j\in E_U$ tending to $z_*$ with $Y_U(z_j)\notin Y_U(Z_U)$. Such choices exist arbitrarily close to $z_*$: $E_U$ is dense, the label map is a submersion there and hence maps open neighborhoods to open subsets of the $(n-2)$-dimensional smooth angular cut, and \eqref{eq:nullimage171} excludes their containment in the exceptional image. Write $q_j=(h_U(z_j),z_j)$. The first-hit extension gives $q_j\to P$. In reference coordinates $u(q_j)=U$ and $V(q_j)\to0$. For the latter assertion, fix any $T_0<t<f(z_*)$. For large $j$, the vertical point $(t,z_j)$ is before the hit, stays in the protected subcollar and tends to $(t,z_*)$. Thus
\[
 \liminf_j V(q_j)\ge V(t,z_*).
\]
Send $t\uparrow f(z_*)$, using that $z_*\in Z_U$ is an actual singular anchor.

Follow the future reference generator of $u=U$ from $q_j$ with its label $Y_U(z_j)$ fixed. Choose $\epsilon>0$ sufficiently small that any such causal segment, parametrized by its candidate time increment $s$, $0\le s\le\epsilon$, stays in a fixed compact subcylinder with spatial base in $B$, provided the segment exists there. This uses the uniform cone speed bound, the interior location of $P$, and $q_j\to P$. The original generator cannot cross the candidate graph, since the graph is disjoint from the original image. While inside this subcylinder it is a point of the first-hit graph over $E_U$: the vertical segment from $T_0$ to that point has endpoints in the protected subcollar, hence stays there by causal convexity and reaches $u=U$ exactly at that point. In particular $t=h_U(z)$ along the generator.

We claim that for all large $j$ the generator exists through the closed time interval $[0,\epsilon]$. Choose $2\epsilon$ within the time margin of the chart and with $2C\epsilon$ smaller than the spatial margin, uniformly for the starting points. Thus no first exit through the sides is possible up to $\epsilon$. If the supremum of the available increments were at most $\epsilon$, the cone bound gives a limit in the compact subcylinder, and continuity of $h_U$ puts that limit on its extended graph. At a base point in $E_U$ this limit is an original interior point of $u=U$, with $V<0$; smooth local continuation along the generator is then possible. The only other case is a base point $z\in Z_U$. The Lipschitz angular extension would give $Y_U(z)=Y_U(z_j)$, contrary to our selection. There are no additional reference endpoints at finite $V$, since the generator remains at the fixed interior $U$ on a full compact angular cut with smooth coefficients on every finite $V$ subinterval. This proves the claim. In particular no completeness assumption in an added extension region was used.

Parametrize these segments as $\lambda_j(s)=(h_U(z_j)+s,z_j(s))$ on $[0,\epsilon]$. Their uniformly bounded cone speeds and compact containment give a uniformly convergent subsequence. Its limit has the form \eqref{eq:path171}, is future causal for the continuous metric, and has strictly increasing time. For clarity, the causal assertion follows by using on small neighborhoods closed constant cones slightly wider than the continuous metric cones, passing to the limit of the endpoint displacements of the Lipschitz curves, and then shrinking the cone enlargement. At almost every parameter the derivative is consequently causal. By monotonicity along the reference generators $V(\lambda_j(s))\ge V(q_j)\to0$. If a limit base point belonged to $E_U$, continuity of the original smooth coordinates at its first-hit point would force a strictly negative limiting $V$. Thus every limit base point is in $Z_U$ and $h_U=f$ there. Continuity of $Y_U$ gives the constant label. Since the graph is achronal, the causal tangent cannot be timelike at any point of differentiability: a strictly timelike tangent would give nearby graph points joined by a strict straight timelike segment in the chart. Its time component is one, so the tangent is nonzero null almost everywhere. Projection to the time axis is one-Lipschitz and covers an interval of length $\epsilon$, proving the Hausdorff one-measure lower bound.

Finally every projected path is connected and lies in the component of its initial point in $Z_U$. If a connected component were compactly contained in $B$, it would be compact (components of the relatively closed $Z_U$ are relatively closed). The continuous function $f$ attains its maximum there, but propagation from a maximizing point increases $f$ while remaining in that same component. This is impossible. Hence the closure of every component meets $\partial B$.\end{proof}

\begin{remark}[Actual angular labels]\label{rem:angle171}
The curve in Theorem~\ref{thm:propagate171} has constant reference terminal angle as well as constant transported cut label. To see this, the fixed-$U$ flow $\Phi_V$ has a uniform continuous limit as $V\uparrow0$ by the uniform bound on $\beta$ (with the angular distance measured using a fixed metric). At any point of the limiting curve, a fixed late vertical point immediately below its graph point is timelike before the corresponding approximating generator points, for all sufficiently large $j$. These paths are in the protected subcollar by causal convexity. The angular inequality of Lemma~\ref{lem:vertical171}, the bounded $u$ range, and then passage of the vertical point to the graph identify the angle of its vertical limit with $\Phi_0(Y_U(z_*))$. This does not establish injectivity of the terminal $u$ label or give a two-dimensional family of angles. In particular propagation of a single null generator is compatible with $\mathcal H^2$-nullity in dimension four.
\end{remark}

\subsection{Consequences for Sobolev confinement}
\begin{corollary}[Single-anchor confinement at $p\ge n-1$]\label{cor:single171}
In the protected collar setting of Section~\ref{sec:advance170} with \eqref{eq:upper170}, assume a candidate $C^0\cap W^{1,p}_{\loc}$ extension has no positive-measure localized crossing. If $p\ge n-1$, there is no accessible interior singular anchor. This improves the $p\ge n$ single-anchor threshold of Theorem~\ref{thm:codim170}; it does not address a causal corner limit that is not a genuine timelike crossing.
\end{corollary}
\begin{proof}
For $p\ge n$ Theorem~\ref{thm:codim170} already gives the conclusion. For $n-1\le p<n$, its Hausdorff estimate gives $\mathcal H^{n-p}(\mathcal A)=0$, hence $\mathcal H^1(\mathcal A)=0$ and $\mathcal H^{n-2}(\mathcal A)=0$ since $n\ge3$. If an anchor exists, use Lemma~\ref{lem:vertical171} and choose a common section with $u<U$ as above. The graph over $Z_U$ lies in $\mathcal A$ and the base projection is Lipschitz, so $\mathcal H^{n-2}(Z_U)=0$. Theorem~\ref{thm:propagate171} produces a path in $\mathcal A$ with positive $\mathcal H^1$ measure, a contradiction.\end{proof}

\begin{corollary}[Spacelike and isolated exits at the quadratic exponent]\label{cor:critical171}
Let $n\ge3$ and $2\le p<n$. Assume a protected collar satisfying \eqref{eq:upper170} and a future graph in a $C^0\cap W^{1,p}_{\loc}$ extension with no localized crossing. From every accessible singular anchor in that graph there starts a locally Lipschitz future causal curve of accessible singular anchors, null almost everywhere. At each such anchor where the graph function is differentiable, the tangent hyperplane is null. This conclusion is restricted to the anchor set. Moreover for each first-hit construction above, a nonempty missing set $Z_U$ cannot have an isolated point or a component compactly contained in $B$. Consequently any one accessible anchor at a spacelike differentiability point, or in a compact missing component, already forces positive-measure localization at $p=2$, without an assumed embedded two-disc.
\end{corollary}
\begin{proof}
Given an anchor, Lemma~\ref{lem:vertical171} allows the choice of $U$ strictly above its vertical limit, so that its base label lies in $Z_U$. For any such first-hit construction the graph over $Z_U$ consists of anchors, and projection onto the base is Lipschitz. Since $n-p\le n-2$, Theorem~\ref{thm:codim170} supplies the nullity required by Lemma~\ref{lem:hit171} for every such $Z_U$. Apply Theorem~\ref{thm:propagate171}. At an anchor over $z_*$ where $f$ is differentiable, write $s=f(z(s))-f(z_*)$. The cone bound yields $|z(s)-z_*|\le Cs$, so a subsequence of $(z(s)-z_*)/s$ tends to some vector $v$. The secant limit $(1,v)$ is causal by continuity of the metric and the cone comparison on arbitrarily small neighborhoods. Differentiability gives $1=\dd f(z_*)v$, so this nonzero causal vector lies in the tangent hyperplane of the graph. That hyperplane cannot be spacelike; by achronality it contains no timelike vector, and therefore is null. The component and isolation statements are direct consequences of propagation. This is a pointwise assertion at differentiability points and does not assume differentiability at almost every point of the exceptional set.\end{proof}

\section{Optical path straightening and automatic accessible-face confinement}\label{sec:advance172}
In four dimensions Section~\ref{sec:advance171} does not rule out a one-dimensional missing set when the connection is square integrable. Here we replace that dimension argument by a timelike path homotopy and a length comparison. The additional reference input is a uniform \emph{first} tangential derivative bound on the compactified double-null coefficients. No transverse derivative of these coefficients is required. A single genuine timelike anchor at an interior null-face label then forces an open family of verticals to exit at that face, already for a continuous candidate metric. This is a statement about accessible anchors, not arbitrary causal limits. In particular it does not contradict the corner examples of Sections \ref{sec:advance168} and \ref{sec:advance169}.

\subsection{The scalar optical control equation}
Retain the protected full-cut collar and its order assumptions from Section~\ref{sec:advance170}. For the new confinement argument we use only the positive upper and lower bounds on $a,\gamma$, the bound on $\beta$, and the following uniform tangential coefficient bounds on compact interior $u$ strips in a finite smooth angular atlas:
\begin{equation}\label{eq:tangent172}
 |\partial_{u,y}a|+|\partial_{u,y}\gamma|+|\partial_{u,y}\beta|\le C.
\end{equation}
These are coordinate derivatives at fixed $V$. The same formulation applies in any smooth interior double-null gauge with these properties. All paths in the next lemma are in one convex angular coordinate patch, compactly contained in a larger patch. No bound on $\partial_V$ of any coefficient is assumed. Fix two interior endpoints $(u_i,V_i,y_i)$, $i=0,1$, with $u_1>u_0$, $V_1>V_0$; the subscript $V_0$ here denotes the first endpoint, not the past edge of the whole collar. Write
\[
 T_V=V_1-V_0,\qquad U=u_1-u_0,\qquad
 F(u,V,y,p)=\frac{1}{2a}\gamma_{AB}(p^A-\beta^A)(p^B-\beta^B).
\]
Every future timelike path is parametrizable by $V$ and satisfies
\begin{equation}\label{eq:control172}
 u'=F(u,V,y,y')+k(V),\qquad k>0 .
\end{equation}
Primes in this subsection denote $V$ derivatives. We work with piecewise smooth timelike paths (with strictly timelike one-sided tangents on each piece). In particular their angular paths have finite $H^1$ energy on the finite regular interval. For the auxiliary scalar ODE one can extend the coefficient functions in $u$ by a smooth bounded map into a larger regular strip, equal to the identity on the compact $u$ range of interest. This preserves uniform bounds and positivity; whenever the resulting solution is monotone and ends at $u_1$ or below, it evaluates the original coefficients. With $p$ an angular coordinate vector we have uniformly
\begin{equation}\label{eq:coeff172}
 0\le F\le C(1+|p|^2),\quad |F_u|+|F_y|\le C(1+|p|^2),\quad F_p=A(p-\beta),\quad c I\le A=\gamma/a\le CI.
\end{equation}
For a given angular path $Y$ with $Y(V_i)=y_i$, write $m[Y]$ for the final $u$ coordinate of the solution $u'=F(u,V,Y,Y')$, starting at $u_0$. This is a scalar minimal control, not a global Lorentzian distance. Comparison by the scalar ODE shows that a timelike lift with endpoints $u_0,u_1$ exists if and only if $m[Y]<u_1$. Indeed any strictly positive slack makes its endpoint strictly larger than the zero-slack endpoint (solve the difference equation with integrating factor). Conversely, for any piecewise smooth weight $w$ with strictly positive one-sided values, the final value of the solution with slack $c w$ is a continuous strictly increasing function of $c\ge0$ and tends to infinity, because $F\ge0$. There is a unique positive $c$ giving endpoint $u_1$ when $m[Y]<u_1$. The solution then stays between $u_0,u_1$ and uses the original coefficients. These statements also hold for the piecewise smooth angular paths used below; ODE dependence can be checked separately on the finitely many regular subintervals or with the usual integral equation.

\begin{lemma}[Low-cost angular straightening with only first tangential derivatives]\label{lem:straight172}
Under \eqref{eq:coeff172}, fix a bounded upper range of $U,T_V$ in the compact reference strip. There is a constant $\varepsilon_0>0$, independent of the closeness of $V_1$ to zero, with the following property. Suppose the endpoints admit a future timelike path in the convex angular patch, and
\begin{equation}\label{eq:smallcost172}
 T_V+\frac{|y_1-y_0|^2}{T_V}\le \varepsilon_0 U.
\end{equation}
Then every such path is timelike-homotopic with fixed endpoints to the path linear in $u,V,y$ (parametrized by $V$). The homotopy stays in the same $u,V$ rectangle and convex angular patch. For sufficiently small $\varepsilon_0$ this linear path has proper time at least $c\sqrt{UT_V}$. All constants are uniform on compact tangential subcollars satisfying the stated bounds.
\end{lemma}
\begin{proof}
Let $Y_0$ be the angular path of the given timelike lift and $Y_1$ its linear interpolation between the endpoints. Put $p_i=Y_i'$, $Y_\lambda=(1-\lambda)Y_0+\lambda Y_1$, $p_\lambda=Y_\lambda'$, $D=\|p_0-p_1\|_{L^2}$, and $b=(T_V+\|p_1\|_{L^2}^2)^{1/2}$. The letter $b$ in this proof is an energy scale, not a null momentum. The timelike inequality and the bounded shift give
\[
 \int |p_0|^2\dd V\le C(U+T_V),\qquad
 T_V+\int |p_\lambda|^2\dd V\le C(U+T_V).
\]
All energies on the right are uniformly bounded on the chosen ranges. Let $u_\lambda$ solve the zero-slack ODE with $Y_\lambda$, and $m(\lambda)=u_\lambda(V_1)$. Differentiate the ODE in $\lambda$; the integrating factor gives
\[
 m'(\lambda)=\int_{V_0}^{V_1} E_\lambda(V)
 \big[F_y\cdot(Y_1-Y_0)+F_p\cdot(p_1-p_0)\big]\dd V,
 \quad E_\lambda(V)=\exp\!\left(\int_V^{V_1} F_u\dd s\right).
\]
Here derivatives of $F$ are evaluated on the zero-slack solution and angular path. The first derivative bound and the preceding energy estimate bound $E_\lambda$ above and away from zero, uniformly in $\lambda$ and the transverse endpoint. The formula is valid since all paths and coefficients on this fixed finite interval are smooth or piecewise smooth and the auxiliary extended ODE has bounded Lipschitz coefficients with integrable time envelope. Using $p_\lambda=p_1+(1-\lambda)(p_0-p_1)$ in the second term gives
\[
 \int E_\lambda F_p\cdot(p_1-p_0)\dd V
 \le -c(1-\lambda)D^2+CbD .
\]
The endpoint equality of the angular paths gives $\|Y_1-Y_0\|_\infty\le \sqrt{T_V}D$. The integral of $|F_y|$ is uniformly bounded by \eqref{eq:coeff172}, so its contribution is at most $CbD$. We have obtained the key one-sided estimate
\begin{equation}\label{eq:straightder172}
 m'(\lambda)\le -c(1-\lambda)D^2+CbD .
\end{equation}
Choose a fixed $K>C/c$. While $(1-\lambda)D\ge Kb$ the endpoint is nonincreasing, and $m(0)<u_1$ by strict timelikeness of the initial lift. On the remaining parameter interval, including the case $D=0$, we have $T_V+\|p_\lambda\|_2^2\le C_K b^2$ and hence $0\le m(\lambda)-u_0\le C' b^2$ by \eqref{eq:coeff172}. Choose $\varepsilon_0$ with $C'\varepsilon_0<1/2$. Condition \eqref{eq:smallcost172} then gives $m(\lambda)<u_1$ throughout. Importantly this does not require any convexity or differentiability in the singular transverse variable.

The linear lift has $u'=U/T_V$, $y'=(y_1-y_0)/T_V$. Since the shift is bounded,
\[
 \gamma(y'-\beta,y'-\beta)\le C\left(\frac{|y_1-y_0|^2}{T_V^2}+1\right)
 \le C\varepsilon_0\frac{U}{T_V}.
\]
Decreasing $\varepsilon_0$ again, we have $-g(\dot\gamma,\dot\gamma)\ge cU/T_V$, giving the asserted length. Let $k_0$ and $k_1$ be the positive slacks of the original and linear lifts, respectively. For each $\lambda$ take $w_\lambda=(1-\lambda)k_0+\lambda k_1$ and use the scalar shooting construction preceding the lemma to find the unique $c_\lambda>0$ with endpoint $u_1$. For clarity, let $P(\lambda,c)$ denote the final value for slack $cw_\lambda$. This is jointly continuous by the integral equation on the common finite partition. For $c_2>c_1$, the difference of the two scalar solutions solves
\[
 d'=A_0(V)d+(c_2-c_1)w_\lambda,\quad d(V_0)=0,
 \qquad |A_0|\le C(1+|p_\lambda|^2),
\]
where $A_0$ is the averaged $u$ derivative of $F$ between the two values. Thus $d(V_1)>0$. At each fixed $\lambda$ two positive parameters on either side of the root bracket $u_1$ strictly, and this persists for nearby $\lambda$. Shrinking the bracket proves continuity of the root. Uniqueness gives $c_\lambda=1$ at both homotopy endpoints. Thus \eqref{eq:control172} with slack $c_\lambda w_\lambda$ gives the required continuous family of piecewise smooth timelike paths. All its angular values remain in the convex patch, and its $u$ coordinate is increasing between the specified endpoints. No part of the homotopy reaches the singular face for these finite endpoints.
\end{proof}

\subsection{Length rigidity at a genuine timelike anchor}
\begin{theorem}[Automatic open-family confinement from a single accessible anchor]\label{thm:confine172}
Let the smooth original spacetime have a protected full-cut collar as in Section~\ref{sec:advance170}, with the positive metric and shift bounds there and \eqref{eq:tangent172}. Suppose a continuous nondegenerate candidate extension has an accessible interior singular anchor in the sense of \eqref{eq:anchor170}, with terminal label $(u_*,0,y_*)$, $u_*\in I$. Then its future graph chart can be shrunk so that \emph{every} vertical above a common regular initial section stays in a compact interior $u$ subcollar and tends to $V=0$. More precisely, for any $U_+>u_*$ sufficiently close to $u_*$ in $I$, there is an open base neighborhood of the anchor on which no vertical reaches $u=U_+$ before its graph endpoint. The candidate metric need only be continuous. On the reference side \eqref{eq:upper170} is not required. It does not assume that the candidate boundary has the reference boundary topology.
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:vertical171}, whose proof requires only the order and coefficient bounds, to take the vertical line through $z_*$ as the anchor. Write its endpoint as $P=(f(z_*),z_*)$. Choose $U_+$ interior and strictly above $u_*$, a lower compact $u$ cut below $u_*$, and a sufficiently late lower $V$ cut. Use a common regular chart slice with $u<U_+$ in a small base neighborhood. The protected order hypothesis ensures that a vertical can escape this strip only through $U_+$ (one may use a still larger compact upper cut). If no open base neighborhood has the asserted property, there are $z_j\to z_*$ whose verticals first reach $u=U_+$ at points $q_j=(t_j,z_j)$ below the graph. All these hits and the preceding line segments are in the protected strip. For any fixed late $t<f(z_*)$, the entire central vertical segment from the common initial slice to $t$ is a compact subset of the open strip with $u<U_+$. Its preimage in the chart has an open neighborhood containing all the corresponding nearby segments, by compactness and continuity of $f$. Thus the first hit on the $j$th vertical comes after $t$ for large $j$. Since $t_j<f(z_j)$ and $f$ is continuous, this proves $q_j\to P$ in candidate coordinates. Monotonicity likewise gives $V(q_j)\to0$. The angular causal estimate
\begin{equation}\label{eq:angle172}
 d_F(y_a,y_b)\le C\big(\sqrt{(u_b-u_a)(V_b-V_a)}+V_b-V_a\big)
\end{equation}
on causal paths in the compact strip follows by integrating the pointwise angular inequality and applying Cauchy--Schwarz. Apply it on the portions of the $j$th vertical from a fixed late $t$ to $q_j$, then send $t\uparrow f(z_*)$. It shows $y(q_j)\to y_*$. This argument does not assume uniform speed bounds in candidate coordinates.

Fix a point $p=(f(z_*)-\delta,z_*)$ of the anchor, sufficiently late, and write $x=-V(p)>0$, $e_p=u_*-u(p)>0$. As $p\to P$, both tend to zero. Its remaining proper time is bounded below by $c\delta$ by uniform timelikeness of the vertical direction in the continuous candidate metric. In the reference collar the timelike length is bounded above by the integral of $\sqrt{2a\dot u\dot V}$. The finite-segment Cauchy--Schwarz inequality and passage to the terminal limit yield
\begin{equation}\label{eq:anchorlength172}
 \delta\le C\sqrt{e_p x} .
\end{equation}
On the same tail \eqref{eq:angle172} gives in a fixed regular angular chart
\[
 |y_*-y(p)|\le C(\sqrt{e_p x}+x).
\]
Choose $p$ sufficiently late, then $j$ sufficiently large with $T_j=V(q_j)-V(p)\in[x/2,x]$ and $U_p=U_+-u(p)\ge U_+-u_*>0$. For these choices
\[
 T_j+\frac{|y(q_j)-y(p)|^2}{T_j}\le C(e_p+x)+o_j(1).
\]
Here $o_j(1)$ is taken with $p$ fixed. First make $C(e_p+x)<\varepsilon_0(U_+-u_*)/2$, then take $j$ large enough that the error is below the same bound. The right side is then less than $\varepsilon_0 U_p$ from Lemma~\ref{lem:straight172}. In particular the straight reference path from $p$ to $q_j$ is future timelike and has length at least $c\sqrt{U_p T_j}\ge c_*\sqrt{x}$, with $c_*>0$ independent of late $p,j$ (the fixed cut $U_+$ is used here).

We must justify comparing this length in the candidate chart; mere existence of a reference connector is not enough. For the fixed $p$ and large $j$ the straight candidate segment from $p$ to $q_j$ is strictly timelike by $q_j\to P$ and the cone comparison. It stays below the achronal graph, by the argument of Lemma~\ref{lem:vertical171}. It is an original path in the protected strip by its causal convexity. All future causal reference paths between these endpoints stay in the compact $u,V$ rectangle and their angular travel is bounded by \eqref{eq:angle172}. Since $x\to0$ and $U_p$ is bounded, the candidate-straight path, when viewed in reference coordinates, and the reference-straight path both stay in a common convex angular patch around $y_*$. Lemma~\ref{lem:straight172} gives a fixed-endpoint timelike homotopy between them.

Here the chart containment along the homotopy follows directly from the cone bound, not from an assumed global equivalence of extension boundaries. Take a small open coordinate cylinder about $P$ in the candidate extension, with its closure in a larger cone-comparison chart; choose $p,q_j$ near enough to $P$ that any future causal curve between them which stays in the cylinder is contained in a strictly smaller compact cylinder. This follows because its time stays between the endpoint times and its spatial travel is at most $C$ times their time difference. For each fixed $p,j$ the homotopy is a continuous map of a compact square into the original spacetime and hence into the extension. On a path contained in this cylinder the sign of the time direction agrees with that at the common initial point by continuity of the timelike cones. Thus the coordinate time is increasing even if other parts of the image in the box are disconnected. The set of homotopy parameters for which the whole path lies in the open cylinder is open; the strict smaller-cylinder containment shows it is also closed by continuity. It contains the candidate-straight path and therefore every path. In particular the reference-straight path lies there. This is the required confinement; the metric may be only continuous on the added region.

A future causal path inside the comparison cylinder has proper time at most $C(t(q_j)-t(p))\le C'\delta$ for large $j$, since the coordinate time increases and the time-normalized cone speeds and metric components are bounded. Consequently the long reference connector gives $\sqrt{x}\le C_*\delta$. Combining with \eqref{eq:anchorlength172} gives $1\le C_*'\sqrt{e_p}$, impossible for sufficiently late $p$. This contradicts the assumed sequence of hits.

We have shown that on some open base neighborhood no vertical reaches $U_+$. Such lines stay in the compact interior strip by the protected order assumption. Both optical coordinates have finite limits and the angular limit exists by \eqref{eq:angle172}. If a limit had $V<0$, it would be a regular original point in that strip, contradicting convergence to a point of the graph disjoint from the original image. Hence every line tends to $V=0$. This proves the open-family assertion and, in particular, a positive-measure localized crossing in the sense of Section~\ref{sec:advance170}.
\end{proof}

\paragraph{Direct interpolation for Rosen waves.}
For the applications in Section~\ref{applications}, one can bypass the shooting argument in Lemma~\ref{lem:straight172}. Keep the endpoints $p,q_j$ and the small-cost estimate in the proof of Theorem~\ref{thm:confine172}. In the common lifted angular patch write $(u^{(0)},y^{(0)})$ for the chart connector in reference coordinates and $(u^{(1)},y^{(1)})$ for the linear reference connector, both parametrized by $V$. The latter has squared timelike speed
\[
 2U_p/T_j-\gamma(V)(\Delta y,\Delta y)/T_j^2\ge U_p/T_j
\]
where $\Delta y=y(q_j)-y(p)$ in the chosen lift. Indeed, with $M$ a uniform upper bound for the operator norm of $\gamma$, the preceding estimate gives
$\limsup_{j\to\infty} M|\Delta y|^2/T_j\le CM(e_p+x)$.
Choose $p$ late enough that this is strictly below $U_+-u_*$ and only then take $j$ large. This yields the asserted bound uniformly in $V$. For their pointwise affine interpolation $(u^{(\lambda)},y^{(\lambda)})$ put
$D_\lambda=2(u^{(\lambda)})'-\gamma(V)((y^{(\lambda)})',(y^{(\lambda)})')$.
The same matrix is used for both paths at a given $V$. Thus
\[
 D_\lambda=(1-\lambda)D_0+\lambda D_1+
 \lambda(1-\lambda)\big|(y^{(1)})'-(y^{(0)})'\big|_{\gamma(V)}^2>0.
\]
The endpoints stay fixed and the interpolation stays in the lifted patch. The cylinder argument above therefore applies directly and gives the same contradiction. This verification works even when $\gamma'$ is not integrable.

\begin{corollary}[Continuity of actual horizon labels]\label{cor:labels172}
In the open base neighborhood obtained in Theorem~\ref{thm:confine172}, the terminal map $z\mapsto (u_\infty(z),y_\infty(z))$ is continuous (after restricting the neighborhood to the protected collar). This conclusion concerns the original coordinate labels and is not yet injectivity or a differentiable equivalence.
\end{corollary}
\begin{proof}
On a compact subbox, the functions $u(f(z)-h,z)$ and $V(f(z)-h,z)$ are continuous in $z$ at each fixed sufficiently small $h>0$. They increase as $h\downarrow0$. Thus $u_\infty$ is lower semicontinuous. At every base point apply Theorem~\ref{thm:confine172} with an arbitrarily close interior upper cut strictly above its $u$ limit. The resulting local bound on neighboring $u$ limits proves upper semicontinuity. For the angles, $V(f(z)-h,z)\to0$ uniformly on the compact subbox by monotonicity and Dini's theorem. Equation \eqref{eq:angle172} on each remaining tail, with a uniform bound for its $u$ increment, gives uniform convergence of the continuous angular functions to $y_\infty$. The limit is continuous.
\end{proof}

\section{The causal endpoint test on two domains}\label{applications}
The preceding results separate two questions. How does one obtain a timelike crossing at the prescribed point? Once such a crossing is available, which vertical observers must approach the same face? On the Rosen products the second question is answered by Theorem~\ref{thm:confine172}. For the first question we use either completeness of the original spacetime or a modulus of continuity of the extension.

\subsection{The product complete to the past}
We now prove Theorem~\ref{thm:rosen197}. Call a point past-accessible if it is reached as in the definition of future accessibility with time reversed. In a comparison box we choose coordinates with vertical future direction, a uniform inner cone of timelike vectors and a uniform outer cone containing all causal vectors. Such boxes exist by continuity.
\begin{lemma}[Local past saturation and a vertical future graph]\label{lem:pastsat197}
Suppose a convex comparison box $B$ contains no past-accessible boundary point of $\mathcal O$. Then every straight future timelike segment in $B$ ending in $\mathcal O$ is wholly in $\mathcal O$, including its starting point. Let $P\in B\setminus\mathcal O$ be a limit of points of $\mathcal O$. In a smaller comparison box centered at $P$, there is a full vertical future graph for $\mathcal O$ through $P$. In particular $P$ is future timelike-accessible.
\end{lemma}
\begin{proof}
If a straight future timelike segment ending in $\mathcal O$ were not wholly in $\mathcal O$, take the past endpoint of the connected component of its parameter preimage of $\mathcal O$ containing the final point. The endpoint is a past-accessible boundary point in $B$, because the segment has a strictly timelike tangent there. This proves saturation. Choose coordinates $P=(0,0)$ with $\partial_t$ uniformly future timelike. For any fixed small $r>0$, $( -r,0)$ is joined by a straight uniformly timelike segment to sufficiently close approximating interior points, hence belongs to $\mathcal O$. Similarly no point in the strict straight timelike future of $P$ in the box can be in $\mathcal O$. Take a smaller time cylinder with common bottom time $-r$ and top time $r$, and restrict its spatial base so the bottom slice is in $\mathcal O$ by openness and the top slice is in the strict timelike future of $P$. By saturation along verticals, the intersection of $\mathcal O$ with each vertical in the cylinder is an initial interval ending at $f(z)\in(-r,r)$, after a further reduction of the base if necessary. The endpoint is not in $\mathcal O$ by openness. Let $C$ be a strict cone-comparison slope. If $f(z')> f(z)+C|z'-z|$, a point at $z'$ slightly below $f(z')$ can be reached by a strictly timelike straight segment from $(f(z),z)$, contradicting saturation. Exchange $z,z'$ to get Lipschitz continuity. Thus the initial intervals form a graph chart and $f(0)=0$; the vertical through $P$ gives a smooth strictly timelike crossing from the original side. The same saturation argument applies to piecewise smooth timelike paths with strictly timelike one-sided tangents. At a break point of a path entering the image use the outgoing smooth piece. We work in the time-oriented lift specified in Section~1, so the chart time direction agrees with that in the image at a possible entry. Two graph points cannot be timelike related, since moving the later point slightly down would contradict saturation. Thus the graph is locally achronal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rosen197}]
\emph{Past completeness.}
Along a future unit timelike geodesic the constants $b=\dot V>0$ and $w_i=\gamma_{ij}\dot y^j$ are conserved, since $\partial_u$ is parallel and the translations $\partial_{y_i}$ are Killing. Normalization gives
\[
 \dot u=\frac{1+\gamma^{ij}w_iw_j}{2b}.
\]
Uniform positive metric bounds show that $\dot u,\dot V,\dot y$ are bounded along each geodesic. Past motion cannot reach either future upper end. In finite past proper time the optical coordinates stay in a compact regular rectangle, and the bounded velocities there give smooth geodesic continuation. Thus the spacetime is past timelike geodesically complete.
Global hyperbolicity was checked in Section~\ref{sec:extension}. Apply the time reverse of \cite[Theorem~3.6]{GLS154} to the time-oriented extension (or its lift). Its past-accessible boundary is empty.

\emph{The central vertical.}
Let $P$ be the hypothesized causal endpoint. Lemma~\ref{lem:pastsat197} gives a graph through $P$. Each fixed point sufficiently late on its central vertical is joined by straight future timelike segments to all sufficiently late points of the original causal curve. These segments lie in the image by the lemma. Monotonicity gives a vertical limit $u_\infty\le u_*<u_+$. Estimate \eqref{travel} yields a limit $y_\infty$, and the vertical must have $V\to0$ since otherwise the limit is interior.

\emph{Confinement and transfer.}
On every compact interior $u$ strip the order hypotheses of Section~\ref{sec:advance170} follow from monotonicity and the product domain. Here $a=1$, $\beta=0$, and all derivatives in \eqref{eq:tangent172} vanish. The central vertical is a timelike anchor with a finite interior $u$ label. Theorem~\ref{thm:confine172} gives an open base of verticals with $V\to0$, so Lemma~\ref{transfer} yields $\gamma'\in L^p$. Constant continuation of $\gamma$ proves the converse, using the fixed-angle lines $u=u_*+V$.
\end{proof}

\subsection{The bounded product}
Past saturation is unavailable after cutting off the past. In the following statement the assumed location of the incoming curve in the chart is essential.
\begin{proposition}\label{graphface}
Consider a Rosen product $(u_-,u_+)\times(-x_0,0)\times\mathbb T^2$ with uniformly positive bounded screen and a positive terminal limit. Suppose a future causal curve approaches $V=0$, $u=u_*\in(u_-,u_+)$ and converges in a continuous extension to a graph point $P$ from below a future graph. Then an open base of graph verticals tends to $V=0$ in a compact interior $u$ strip. If the extension is in $W^{1,p}_{\loc}$, then $\gamma'\in L^p$ near zero.
\end{proposition}
\begin{proof}
Take a fixed late point $q$ of the vertical through $P$. All sufficiently late points of the given curve lie strictly to its timelike future by straight chart segments. These segments lie below the graph. Otherwise, following the segment from an intersection with the graph and then continuing vertically to the graph would violate local achronality. Consequently $u(q)\le u_*$ by monotonicity in the original spacetime. Letting $q$ increase to $P$ bounds its vertical limit away from $u_+$, and a fixed earlier point bounds it away from $u_-$. Estimate \eqref{travel} gives angular convergence. A negative limiting $V$ would give an interior endpoint. The central vertical therefore satisfies \eqref{eq:anchor170}, possibly at a label smaller than $u_*$. Apply Theorem~\ref{thm:confine172} and Lemma~\ref{transfer} as above.
\end{proof}

\needspace{12\baselineskip}
\begin{proof}[Proof of Theorem~\ref{main}]
If $J_\Phi$ converges, Lemma~\ref{lem:growth169} and Theorem~\ref{thm:orlicznegative169} give the simultaneous construction. Conversely suppose $J_\Phi$ diverges. The power lower bound implies $\widetilde g\in W^{1,p_0}_{\loc}$, and Theorem~\ref{thm:orliczpositive169} puts the incoming curve below a future graph through its endpoint. This also establishes the universal accessibility assertion. Proposition~\ref{graphface} now gives some $\delta_0>0$ such that $\gamma'\in L^{p_0}(-\delta_0,0)$. Choose $0<\delta<\min(\delta_0,x_0)$ small enough for the lower screen estimate of Section~\ref{sec:advance168} to hold throughout $(-\delta,0)$. Setting $x=-V=e^{-\ell}$ gives
\[
 \int_{-\delta}^0|\gamma'(V)|^{p_0}\,\dd V
 \ \ge c\int_{\log(1/\delta)}^\infty e^{(p_0-1)\ell}\ell^{-sp_0}\,\dd\ell
 =\infty,
\]
since $p_0>1$. Thus divergence holds on the very interval where integrability was deduced.
This excludes every interior causal endpoint under the divergent test.
\end{proof}

\needspace{13\baselineskip}
\begin{corollary}[Finite powers on the same wave]
For the logarithmic vacuum wave of Section~\ref{sec:advance168}, the following sets give all exponents $p$ for which a continuous $W^{1,p}_{\loc}$ extension admits the indicated type of endpoint at $V=0$ with interior limiting $u$.
\begin{center}
\small\normalfont
\begin{tabular}{@{}lcc@{}}
\toprule
Original domain & Causal endpoint & Smooth timelike crossing\\
\midrule
Past-complete product \eqref{eq:rosen197} & $\{1\}$ & $\{1\}$\\
Bounded restriction \eqref{eq:rosen168} & $[1,\infty)$ & $\{1\}$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
For the past-complete product use Theorem~\ref{thm:rosen197} and the estimate $|\gamma'(-x)|\asymp x^{-1}\ell^{-s}$ with $s>1$. On the bounded product Theorem~\ref{thm:corner168} gives every finite power. A locally bounded gradient satisfies the test for $\Phi(t)=e^t-1$, for which $J_\Phi=\infty$, so Theorem~\ref{main} excludes $p=\infty$. A smooth timelike crossing from the specified face lies below an adapted graph by \cite[Remark~2.6(2)]{SbierskiUnique}, and Proposition~\ref{graphface} excludes $p>1$. Freezing the screen realizes $p=1$ on both domains.
\end{proof}

In particular, the change in the causal spectrum comes entirely from limits without a timelike crossing at the limit point. The smooth upper longitudinal side is irrelevant to these face-specific statements. The face-specific results do not address the simultaneous upper corner $u=u_+$, $V=0$ for the one-sided product. All extensions considered here are metric extensions, with no field equation required on the added side.
\needspace{24\baselineskip}

\end{document}